\documentclass[11pt,letterpaper]{article}

\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{upquote,lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{mathrsfs}
\usepackage[colorlinks=true]{hyperref}

\hypersetup{
  colorlinks=true,
  hypertexnames=false,
  pdftitle={Poisson–Dirichlet Universality for Luce Permutations with No Limiting Rate Mass at Zero},
  pdfauthor={Christopher D. Long}
}

\allowdisplaybreaks

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\Corr}{\operatorname{Corr}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Unif}{\operatorname{Unif}}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\GEM}{\operatorname{GEM}}
\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\,d}
\newcommand{\eps}{\varepsilon}
\newcommand{\cS}{\mathcal S}
\newcommand{\cH}{\mathcal H}
\newcommand{\cG}{\mathcal G}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cC}{\mathcal C}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\title{Poisson--Dirichlet Universality for Luce Permutations\\
       with No Limiting Rate Mass at Zero}
\author{Christopher D. Long\thanks{Email: \texttt{galizur@gmail.com}}}
\date{3 December 2026}

\hypersetup{allcolors=blue!50!black}
\begin{document}
\maketitle

\begin{abstract}
A Luce permutation ranks independent exponential clocks with prescribed
positive rates. Normalize the rates by their maximum. If their empirical
distribution converges weakly to a law with no atom at zero, then for every
deterministic assignment of rates to labels the cycle lengths, divided by
the number of labels, converge in size-biased order in $\ell^1$ to $\GEM(1)$, the ranked lengths converge in $\ell^1$
to $\PD(1)$, and the cycle fraction of a uniform label converges to the
uniform law. This gives the longest-cycle distribution and all its positive
moments for this class, including every rearrangement of the Sukhatme weights
singled out by Chatterjee, Diaconis, and Kim.

A two-colour marking of the clocks leaves a uniform permutation of weighted
paths and gives a direct proof. For rates in a fixed multiplicative band we
obtain the sharp order $(1+\log n)/n$ in $\ell^1$ Wasserstein distance for
both ranked and size-biased lengths. A finite bound allows exceptional
rates and gives explicit rates for power spectra. It also gives convergence
for growing log-linear spectra up to $\limsup\beta_n/\log n\le1/2$.
For comparable rates, weighting the law by $q$ to the number of cycles,
with fixed $0<q\le1$, gives $\PD(0,q)$ and $\GEM(0,q)$ limits.
The induced partition of $r$ uniform sampled labels is within
$O_{\kappa,q}(r^2/n)$ in total variation of the Ewens$(q)$ sampling law.
A separate conditional exploration yields estimates after deletion. We retain
the spectral-gap criteria for regularly varying and dyadic rate laws, the
slowly varying no-gap theorem, and the two-block examples at a zero atom.
\end{abstract}


\section{Introduction}
\label{sec:introduction}

Let $X_{n,1},\ldots,X_{n,n}$ be independent exponential random variables with
positive rates $\theta_{n,1},\ldots,\theta_{n,n}$.  Their increasing order
defines the label-to-position permutation
\begin{equation}
  \sigma_n(i)=1+\#\{j:X_{n,j}<X_{n,i}\}.
  \label{eq:luce-permutation}
\end{equation}
This is the exponential-race representation of the Plackett--Luce ranking
model; see Luce~\cite{Luce1959}, Plackett~\cite{Plackett1975}, and
Chatterjee--Diaconis--Kim~\cite{CDK2024}.  Multiplying all rates by one
positive constant leaves the permutation unchanged.

The cycle structure of a uniform random permutation is governed by the Ewens
parameter-one law~\cite{Ewens1972}.  Its normalized ranked cycles converge to
Kingman's $\PD(1)$ distribution, while their size-biased order converges to the
$\GEM(1)$ residual-allocation law; see Kingman~\cite{Kingman1975} and
Pitman~\cite[Chapter~3]{Pitman2006}.  For Luce permutations the entry law,
permuton, local patterns, and short-cycle behavior may be highly nonuniform.
The question addressed here is whether the macroscopic cycle partition
nevertheless retains the uniform-permutation limit.

\subsection{Recent Luce models and the cycle questions}

Chatterjee, Diaconis, and Kim~\cite{CDK2024} developed the enumerative theory
of the Tsetlin library and explicitly asked for the number of cycles, the
longest cycle, the order, and the longest increasing subsequence of a
Luce-distributed permutation.  They also singled out the decreasing weights
$n,n-1,\ldots,1$, arising from exponential spacings, and called them the
Sukhatme weights.  Borga, Chatterjee, and Diaconis~\cite{BCD2026} subsequently
proved permuton and local-limit theorems, limiting pattern laws, a quenched
Benjamini--Schramm limit, and an inversion central limit theorem.  Their
Sukhatme permuton is singular at an endpoint and its pattern statistics are
far from uniform, making the macroscopic-cycle question especially natural. Sellke
and Wang~\cite{SellkeWang2026} obtain joint laws for fixed collections of
short-cycle lengths, including a different normalization at power-law
endpoints. Here the cycle lengths are measured on the scale of $n$.

A related but different source of Poisson--Dirichlet limits is the model of
random standardized permutations studied by Guerder~\cite{Guerder2026}.  In
that model one standardizes an i.i.d. word, and a uniform upper bound on the
largest letter probability yields a $\PD(1)$ limit for large cycles.  The
present model instead starts from independent continuous clocks with a
deterministic triangular array of rates.  Our criterion permits
rates arbitrarily close to zero, and is invariant under every deterministic
assignment of a prescribed asymptotic rate spectrum to the labels.

This arrangement invariance is a central point.  Permuton and local-statistic
limits naturally retain the coupling between labels and rates
\cite{BCD2026}; the macroscopic cycle partition proved below depends only on
the limiting marginal distribution of the normalized rates.

This paper extends the author's earlier comparable-rate theorem
\cite{LongPD2026}, whose full scope, including arrays without a limiting
empirical rate law, is recovered in Corollary~\ref{cor:comparable}.  The conditional argument retains
its clock-slab and residual permanental framework, adaptive relative-prefix
estimates, rooted exploration, and deletion-regeneration argument, reproducing
the necessary proofs here. The first version of the present paper
\cite{LongSpectralV1} used a strict spectral gap to control orbit occupation.
Theorem~\ref{thm:main-spectral} removes that hypothesis. The bounded-density
estimate in Lemma~\ref{lem:bounded-stability} and the cutoff choices in
Proposition~\ref{prop:residual-uniforms} extend the argument to every
limiting rate law on $(0,1]$. The marking proof below gives an independent
route to the unconditional cycle partition. The conditional estimates after
specified deletions also enter the microscopic--macroscopic independence
theorem of \cite{LongPeeling}.

\subsection{The exponential channel}

Normalize
\[
  r_{n,i}=\frac{\theta_{n,i}}{\max_j\theta_{n,j}}\in(0,1]
\]
and let
\begin{equation}
  \nu_n=\frac1n\sum_{i=1}^n\delta_{r_{n,i}}
  \label{eq:empirical-rate-law}
\end{equation}
be the empirical normalized rate law.  Suppose first that
$\nu_n\Rightarrow\nu$ on $[0,1]$.  The limiting exponential channel is obtained
by sampling $R\sim\nu$ and then sampling $T\mid R=r\sim\Exp(r)$.  Its time
marginal has density
\begin{equation}
  B_\nu(t)=\int_{(0,1]} r e^{-rt}\,\nu(\dd r),
  \qquad
  \mu_\nu(\dd t)=B_\nu(t)\dd t.
  \label{eq:Bnu}
\end{equation}
When $\nu(\{0\})=0$, $\mu_\nu$ is a probability measure.  Define
\begin{equation}
  (C_\nu f)(r)=\int_0^\infty f(t)r e^{-rt}\dd t,
  \qquad
  C_\nu:L^2(\mu_\nu)\longrightarrow L^2(\nu).
  \label{eq:channel}
\end{equation}
This is conditional expectation of $f(T)$ given $R=r$.  It preserves constants
and is an $L^2$ contraction.  Its mean-zero norm
\begin{equation}
  q(\nu)=
  \norm{C_\nu}_{L^2_0(\mu_\nu)\to L^2_0(\nu)}
  \label{eq:qnu}
\end{equation}
is the maximal $L^2$ correlation between the latent rate and its observed
clock time. A strict bound gives a linear estimate for orbit balance.

Let $U_1,U_2,\ldots$ be independent $\Unif(0,1)$ variables.  We write
$\GEM(1)$ for
\[
 U_1,\quad (1-U_1)U_2,\quad
 (1-U_1)(1-U_2)U_3,\ldots,
\]
and $\PD(1)$ for its decreasing rearrangement.  Put
\[
 \cS^\downarrow
 =\left\{x_1\ge x_2\ge\cdots\ge0:
          \sum_{j\ge1}x_j=1\right\},
\]
with the $\ell^1$ metric.  If
$L_{n,1}\ge L_{n,2}\ge\cdots$ are the cycle lengths of $\sigma_n$, let
$\widetilde L_{n,1},\widetilde L_{n,2},\ldots$ be their size-biased deletion
order: at each stage choose a vertex uniformly from the residual set, record
its cycle length, delete that cycle, and repeat.

\begin{theorem}[Poisson--Dirichlet universality]
\label{thm:main-spectral}
Assume that
\[
  \nu_n\Rightarrow\nu,
  \qquad \nu(\{0\})=0.
\]
Then
\begin{equation}
 \left(\frac{\widetilde L_{n,1}}n,
       \frac{\widetilde L_{n,2}}n,\ldots\right)
 \Rightarrow \GEM(1)
 \quad\text{in }\ell^1,
 \label{eq:gem-main}
\end{equation}
and
\begin{equation}
 \left(\frac{L_{n,1}}n,
       \frac{L_{n,2}}n,\ldots\right)
 \Rightarrow \PD(1)
 \quad\text{in }\cS^\downarrow.
 \label{eq:pd-main}
\end{equation}
If $I_n$ is a uniformly chosen label and $\mathscr L_n(I_n)$ is the length of
its cycle, then
\begin{equation}
  \frac{\mathscr L_n(I_n)}n\Rightarrow\Unif(0,1).
  \label{eq:uniform-root-main}
\end{equation}
The conclusion depends only on the limiting rate marginal $\nu$; no
regularity assumption is imposed on the assignment of rates to labels.
\end{theorem}

For a prescribed rate multiset at each $n$, convergence in bounded-Lipschitz
distance is uniform over its deterministic arrangements. Otherwise choosing
an offending arrangement along a subsequence would contradict the theorem.
The convergence of the empirical spectrum can be weakened to a condition on
all of its limit points.

\begin{corollary}[Subsequential criterion]
\label{cor:subsequential-spectral}
Suppose that every weak subsequential limit $\nu$ of $(\nu_n)$ satisfies
$\nu(\{0\})=0$.  Then
\eqref{eq:gem-main}--\eqref{eq:uniform-root-main} hold.
\end{corollary}

\begin{proof}
Every subsequence has a further subsequence along which $\nu_n$ converges.
Theorem~\ref{thm:main-spectral} identifies the same universal limit on every
such refinement.  The subsequence principle gives the result.
\end{proof}

The criterion also has a quenched random-environment form.

\begin{corollary}[Random rate environments]
\label{cor:random-environment}
Let the positive rate vectors
$\boldsymbol\theta_n=(\theta_{n,1},\ldots,\theta_{n,n})$ be random and
independent of the exponential variables used to generate the ranking.
Suppose their empirical normalized laws $\nu_n$ converge in probability, in
the weak topology, to a deterministic law $\nu$ satisfying
$\nu(\{0\})=0$.  Conditional on
$\boldsymbol\theta_n$, the laws in \eqref{eq:gem-main} and
\eqref{eq:pd-main} converge in probability, in bounded-Lipschitz distance, to
$\GEM(1)$ and $\PD(1)$, respectively.  In particular, the corresponding
annealed convergences hold.
\end{corollary}

\begin{proof}
From every subsequence one may extract a further subsequence along which
$\nu_n\Rightarrow\nu$ almost surely.  For almost every realization of the rate
environment, Theorem~\ref{thm:main-spectral} applies to the resulting
deterministic triangular array, so the conditional bounded-Lipschitz distance
tends to zero almost surely.  The subsequence criterion for convergence in
probability proves the quenched assertion, and bounded convergence gives the
annealed one.
\end{proof}

The theorem gives the longest-cycle law explicitly.

\begin{corollary}[Longest cycle and moment convergence]
\label{cor:longest-cycle}
Under the hypotheses of Theorem~\ref{thm:main-spectral}, let $P_1$ denote the
largest part of a $\PD(1)$ partition.  Then
\begin{equation}
  \frac{L_{n,1}}n\Rightarrow P_1,
  \qquad
  \Ee\left(\frac{L_{n,1}}n\right)^s\longrightarrow\Ee P_1^s
  \quad(s>0).
  \label{eq:longest-cycle}
\end{equation}
In particular,
\[
  \frac{\Ee L_{n,1}}n\longrightarrow\lambda_{\rm GD},
\]
where $\lambda_{\rm GD}=\Ee P_1$ is the Golomb--Dickman constant.  These
conclusions answer the longest-cycle question of
Chatterjee--Diaconis--Kim~\cite{CDK2024} throughout the class of Theorem~\ref{thm:main-spectral}, including every
rearrangement of the Sukhatme weights they singled out.
\end{corollary}

\begin{proof}
The largest-coordinate map is continuous on $\cS^\downarrow$ in the
$\ell^1$ metric.  Equation~\eqref{eq:pd-main} therefore gives the distributional
limit.  Since $0\le L_{n,1}/n\le1$, every positive moment converges.  The
identification of $\Ee P_1$ with the Golomb--Dickman constant is classical;
see Shepp and Lloyd~\cite{SheppLloyd1966}.
\end{proof}

The theorem includes the uniformly comparable regime: support in $[c,1]$
gives a common exponential component and hence
$q(\nu)\le\sqrt{1-c}<1$.  The new phenomenon is that support may reach zero.
Regular variation gives a class for which the stronger linear orbit estimate holds.

\begin{theorem}[Regularly varying channel gap]
\label{thm:rv-gap}
Let $\nu$ be a probability law on $(0,1]$, and put
\[
 F_\nu(x)=\nu((0,x]).
\]
If $F_\nu$ is regularly varying at zero with index $\alpha>0$, then
$q(\nu)<1$.  In particular, for every $\alpha>0$,
\begin{equation}
  \nu_\alpha(\dd r)=\alpha r^{\alpha-1}\one_{(0,1)}(r)\dd r
  \label{eq:power-law-law}
\end{equation}
has a strict channel gap.
\end{theorem}

\begin{corollary}[Power-law rate spectra]
\label{cor:power-law-spectra}
Fix $\gamma>0$.  Suppose that, for each $n$, the multiset of rates is
\[
  \{1^\gamma,2^\gamma,\ldots,n^\gamma\},
\]
assigned to the labels in an arbitrary deterministic order.  Then
\eqref{eq:gem-main}--\eqref{eq:uniform-root-main} and
\eqref{eq:longest-cycle} hold.  The case $\gamma=1$ includes every
rearrangement of the Sukhatme rates.
\end{corollary}

\begin{corollary}[Regularly varying spectra]
\label{cor:regularly-varying}
Let $(a_m)_{m\ge1}$ be a positive regularly varying sequence of index
$\gamma>0$, and for each $n$ assign the multiset
$\{a_1,\ldots,a_n\}$ to the labels in an arbitrary deterministic order.
Then \eqref{eq:gem-main}--\eqref{eq:uniform-root-main} and
\eqref{eq:longest-cycle} hold.
\end{corollary}

Regular variation is used to identify the limiting empirical spectrum and to
prove its spectral gap.  We use the uniform convergence theorem, Potter bounds,
and Karamata's Abelian theorem from
Bingham--Goldie--Teugels~\cite{BGT1987}.  Standard compactness, maximal
inequalities, and weak-convergence facts are taken from
Kallenberg~\cite{Kallenberg2002}, Durrett~\cite{Durrett2019},
Billingsley~\cite{Billingsley1999}, and Dudley~\cite{Dudley2002}.

Two estimates drive the conditional proof. The channel controls the deviation of a bounded
orbit occupation from stationarity, uniformly over finite partitions. Late
clock rows are controlled by the exact finite-state inequality
\[
  \sum_b\frac{(\sum_{a\in D}p_aP_{ab})^2}{p_b}\le p(D)
\]
for every stochastic matrix $P$ with positive stationary law $p$.  This replaces the
global Hilbert--Schmidt estimate that would fail for the Sukhatme kernel.
Sections~\ref{sec:channel}--\ref{sec:regeneration} develop the orbit and
regeneration argument, Section~\ref{sec:rv-gap} proves the regularly varying
gap, Section~\ref{sec:applications} gives the principal applications, and
Section~\ref{sec:boundary} proves the dyadic-doubling criterion and the slowly
varying boundary theorem before recording the remaining spectral and multiscale
questions.

\subsection{A direct proof by marking the clocks}
\label{sec:short-marking}

Here is a proof of Theorem~\ref{thm:main-spectral} independent of the
conditional exploration in Sections~\ref{sec:channel}--\ref{sec:regeneration}.
It uses the common exponential component from \cite{LongMarks,LongCount,LongOrder}
twice, once to cut paths and once to estimate the cycles missed by the cuts.

\begin{proof}[Direct proof of Theorem~\ref{thm:main-spectral}]
Use normalized clocks $T_i\sim\Exp(r_i)$, suppressing $n$ in the indices.
Given the labelled clocks, independently colour each outgoing edge
$i\to\sigma(i)$ red or blue with probability
$p_i=\tfrac12 e^{-(1-r_i)T_i}$ for each colour, and leave it uncoloured
with probability $1-2p_i$. Since $2p_i r_i e^{-r_it}=r_i e^{-t}$
when $T_i=t$, the indicators of receiving either colour are independent
Bernoulli variables with means $r_i$. The clocks on this set have the
common $\Exp(1)$ law, and their colours are independent fair coin tosses.
The same argument for red alone gives probabilities $r_i/2$ and the same
common clock law.

For either choice of marks, reveal their source labels, the clocks on the
complement, and the sorted marked times without their labels. This data
determines the target ranks of the marked edges and every unmarked edge.
Cut the marked edges. The remaining graph consists of intact cycles and
one directed path per mark, starting at a marked target and ending at a
marked source. Isolated vertices count as paths. The missing assignment
is a uniform bijection, so reconnecting gives a uniform permutation of
these paths conditional on their vertex sets. With both colours revealed
only as a union, the colours on its targets are still iid fair coins,
independent of the bijection.

\emph{Cycles missed by red.}
For $T>0$ call a source good if $T_i\le T$. Let $D$ count the other
sources and $c=e^{-T}/2$. Then $p_i\ge c$ on good sources and
$\Ee D/n\to\int e^{-rT}\nu(\dd r)$. Fix an integer $s\ge1$.
Cycles with no good source, and cycles of length greater than $s$ with
fewer than $s/2$ good sources, together use at most $2D$ vertices.
In every other cycle of length greater than $s$, conditional on all
clocks the probability of missing red is at most $(1-c)^{s/2}$.
In a cycle of length at most $s$ containing a good source, choose one such
source as a function of the clocks. Conditional on missing red, it is blue
with probability $p_i/(1-p_i)\ge c$. Thus the expected mass of these short
red-free cycles is at most $c^{-1}$ times the expected mass of short cycles
meeting the union of the colours.

Write $M$ for the number of union marks. A physical cycle of length at most
$s$ uses at most $s$ paths. Given the union reveal with $M>0$, the number
of paths in the cycle of any fixed path is uniform on $1,\ldots,M$.
Weighting by its physical length bounds the last expected mass by
$n\min(1,s/M)$. There is zero marked-cycle mass when $M=0$.
Since $\Ee M/n\to\int r\nu(\dd r)>0$, a Bernoulli lower-tail bound
gives $\Ee[\min(1,s/M)\one_{\{M>0\}}]=O(s/n)$ for fixed $s$.
For the total mass $H_0$ of red-free cycles this gives
\[
 \limsup_n \Ee H_0/n\le 2\int e^{-rT}\nu(\dd r)+(1-c)^{s/2}.
\]
First send $s$ to infinity and then $T$ to infinity. The absence of an atom
at zero gives $H_0/n\to0$ in mean.

\emph{Path lengths.}
Given the clocks, an oriented simple arc of $k$ consecutive edges
with at least $k/2$ good sources avoids red with probability at most
$(1-c)^{k/2}$. There are at most $n^2$ arcs in the given permutation.
With probability tending to one every red-free arc of length
$k\ge K_T\log n$ therefore has more than $k/2$ bad sources, for a fixed
sufficiently large $K_T$. Such an arc has $k\le 2D$.
A red path with $h$ vertices has $h-1$ surviving edges. Markov's
inequality, followed by $T\to\infty$, gives $\max h/n\to0$ in probability.

\emph{Weighted paths.}
Condition on the red reveal, with total path weight $W=n-H_0>0$.
The cycle partition of a uniform permutation of the paths has the
Ewens$(1)$ paintbox representation \cite[Chapter~3]{Pitman2006}:
given independent $P\sim\GEM(1)$, assign each path independently to box
$j$ with probability $P_j$. The sets of paths in occupied boxes have the
same law as the cycle partition. If $Q_j$ is the fraction of $W$ in box
$j$, then $\Ee[Q_j\mid P]=P_j$ and
$\Var(Q_j\mid P)\le \max h/W$, conditional also on the red reveal.
For fixed $k$ the first $k$ coordinates approach $P_j$ in mean, and the
expected sum of both tails is $2^{1-k}$. Since $W/n\to1$, restoring the
red-free cycles and sorting gives ranked convergence in $\ell^1$.
Size-biased ordering preserves this convergence in law at $\PD(1)$:
couple each of finitely many successive draws using a common uniform
variable on the cumulative masses. The limiting residual mass is positive
at each finite step, and the uniforms avoid the countably many interval
endpoints almost surely. The expected limiting residual after $k$ draws
is $2^{-k}$. Truncating and then sending $k$ to infinity proves the
size-biased assertion. Its first coordinate gives the uniform-root law.
\end{proof}

Section~\ref{sec:marking-rates} obtains finite-size rates by charging
one or two specified marks and coupling weighted paths directly to
uniform stick breaking.

\section{The limiting exponential channel}
\label{sec:channel}

\subsection{Marked subsequential limits}

Fix an arbitrary subsequence.  Since $[0,1]^2$ is compact, after passage to a
further subsequence the marked empirical measures
\begin{equation}
  \eta_n=\frac1n\sum_{i=1}^n\delta_{(i/n,r_{n,i})}
  \label{eq:marked-empirical}
\end{equation}
converge weakly to a probability measure $\eta$ on $[0,1]^2$.  Its first
marginal is Lebesgue measure and its second marginal is $\nu$.  Choose a
disintegration
\begin{equation}
  \eta(\dd x,\dd r)=\dd x\,\eta_x(\dd r).
  \label{eq:disintegration}
\end{equation}
Since $\nu(\{0\})=0$, we have $\eta_x(\{0\})=0$ for almost every $x$.

Put
\begin{equation}
  A(t)=\int_{(0,1]}(1-e^{-rt})\nu(\dd r),
  \qquad B(t)=A'(t)=B_\nu(t).
  \label{eq:A-and-B}
\end{equation}
Then $A$ is continuous and strictly increasing from $0$ to $1$.  Let
$\tau=A^{-1}:(0,1)\to(0,\infty)$ and define
\begin{equation}
  g_x(t)=\int_{(0,1]}r e^{-rt}\eta_x(\dd r),
  \qquad
  \rho(x,y)=\frac{g_x(\tau(y))}{B(\tau(y))}.
  \label{eq:marked-kernel}
\end{equation}

\begin{lemma}[Bistochastic marked kernel]
\label{lem:bistochastic}
The kernel $\rho$ is bistochastic up to null sets:
\[
  \int_0^1\rho(x,y)\dd y=1
  \quad\text{for a.e. }x,
  \qquad
  \int_0^1\rho(x,y)\dd x=1
  \quad\text{for a.e. }y.
\]
\end{lemma}

\begin{proof}
Under the change of variables $y=A(t)$, $\dd y=B(t)\dd t$, and therefore
\[
 \int_0^1\rho(x,y)\dd y
 =\int_0^\infty g_x(t)\dd t
 =\int_{(0,1]}\eta_x(\dd r)=1.
\]
Also $\int_0^1g_x(t)\dd x=B(t)$, which proves the column identity.
\end{proof}

Let $K_\eta$ be the integral operator with kernel $\rho$ on $L^2[0,1]$.
The next factorization explains why the arrangement of rates cannot worsen the
spectral contraction of their marginal law.

\begin{lemma}[Channel domination]
\label{lem:channel-domination}
On mean-zero subspaces,
\begin{equation}
  \norm{K_\eta}_{L^2_0\to L^2_0}\le q(\nu).
  \label{eq:marked-gap}
\end{equation}
\end{lemma}

\begin{proof}
Let $U:L^2(0,1;\dd y)\to L^2(\mu_\nu)$ be the unitary map
$(Uf)(t)=f(A(t))$.  Define
\[
 (C_\eta h)(x)=\int_0^\infty h(t)g_x(t)\dd t
\]
after which $K_\eta=C_\eta U$.
For $k\in L^2(\nu)$ put
\[
  (Jk)(x)=\int k(r)\eta_x(\dd r).
\]
Jensen's inequality gives
\[
 \norm{Jk}_{L^2(\dd x)}^2
 \le\int_0^1\int |k(r)|^2\eta_x(\dd r)\dd x
 =\norm{k}_{L^2(\nu)}^2.
\]
Fubini's theorem shows that $C_\eta=JC_\nu$.  Both factors preserve constants
and means.  Hence the mean-zero norm of $C_\eta$ is at most $q(\nu)$, and the
unitary map $U$ does not change the norm.
\end{proof}

\begin{remark}
The quantity $q(\nu)$ is the maximal $L^2$ correlation between the latent rate
$R$ and its exponential observation $T$.  We use only the operator definition
\eqref{eq:qnu}; no compactness of the channel is assumed.
\end{remark}

\begin{lemma}[Stability of bounded occupations]
\label{lem:bounded-stability}
Let $\Pi$ be the orthogonal averaging projection onto a finite measurable
partition of $[0,1]$ with positive cell masses, or the identity. For a real
$w=\Pi w$ of mean zero with $\norm{w}_\infty\le2$, put
$\epsilon=\norm{w-\Pi K_\eta^*w}_2$. Then
\[
 \norm{w}_2\le\Omega_\nu(\epsilon),\qquad
 \Omega_\nu(t)=\inf_{0<a\le1}
 \left(16\nu((0,a))+\frac{4e\,t}{a A(1)}\right)^{1/2}.
\]
The modulus is nondecreasing and tends to zero at zero for every
$\nu$ in Theorem~\ref{thm:main-spectral}.
\end{lemma}

\begin{proof}
Write $g=K_\eta^*w$. Bistochasticity gives $|g|\le2$ and the identity
\[
 D:=\iint\rho(x,y)(w(x)-g(y))^2\dd x\dd y
   =\norm{w}_2^2-\norm{g}_2^2.
\]
Since $\norm{\Pi g}_2\le\norm{g}_2\le\norm{w}_2\le2$, the triangle
inequality gives $D\le(\norm{w}_2+\norm{\Pi g}_2)\epsilon\le4\epsilon$.

For $0<y\le A(1)$, clock time is at most one and $B(\tau(y))\le1$.
Consequently $\rho(x,y)\ge ae^{-1}h_a(x)$ with
$h_a(x)=\eta_x([a,1])$. Its missing mass is
$\int(1-h_a(x))\dd x=\nu((0,a))$. For each such $y$, centering gives
$\int(w(x)-g(y))^2\dd x=\norm{w}_2^2+g(y)^2$. Removing the weight
$1-h_a$ costs at most $16\nu((0,a))$ since $|w-g|\le4$. Integrating
over this interval in $y$ gives
\[
 D\ge ae^{-1}A(1)\bigl(\norm{w}_2^2-16\nu((0,a))\bigr).
\]
Take the infimum in $a$. For convergence of the modulus, first fix $a$, let
$t$ tend to zero, then let $a$ decrease to zero. Here $A(1)>0$. All
quantities on the right depend only on the rate marginal.
\end{proof}

\section{Clock slabs and residual permanental matchings}
\label{sec:slabs}

Work along the marked subsequence fixed in Section~\ref{sec:channel}.  Replace
the original clocks by
\[
  T_{n,i}=(\max_j\theta_{n,j})X_{n,i}\sim\Exp(r_{n,i});
\]
their order, and hence $\sigma_n$, is unchanged.

Fix $T>0$ and a finite partition
\begin{equation}
  0=t_0<t_1<\cdots<t_d=T,
  \qquad \max_a(t_a-t_{a-1})\le h,
  \label{eq:time-partition}
\end{equation}
and append $I_\star=(T,\infty)$.  Put
\[
 I_a=(t_{a-1},t_a],\qquad
 H_{n,a}=\{i:T_{n,i}\in I_a\},\qquad
 m_{n,a}=|H_{n,a}|.
\]
The tail state is defined analogously.  If
$M_{n,a}=\sum_{c\le a}m_{n,c}$, the ranks occupied by $H_{n,a}$ form the
interval
\[
 Q_{n,a}=\{M_{n,a-1}+1,\ldots,M_{n,a}\}.
\]
Define
\begin{equation}
 N_{n,ab}=|Q_{n,a}\cap H_{n,b}|,
 \qquad p_{n,a}=\frac{m_{n,a}}n,
 \qquad P_{n,ab}=\frac{N_{n,ab}}{m_{n,a}}.
 \label{eq:finite-slab-matrix}
\end{equation}
On the high-probability events used below all rows are nonempty.  The matrix
$P_n$ is stochastic and $p_nP_n=p_n$.

Let
\[
 J_a=(A(t_{a-1}),A(t_a)],\qquad J_\star=(A(T),1],
 \qquad p_a=|J_a|,
\]
and
\begin{equation}
 q_{ab}=\int_{J_a\times J_b}\rho(x,y)\dd x\dd y,
 \qquad P_{ab}=q_{ab}/p_a.
 \label{eq:limit-slab-matrix}
\end{equation}
Every $p_a$ and $q_{ab}$ is positive.

\subsection{The slab law}

For a partition endpoint $U$, let $D(U)$ denote the union of slab states whose
clock intervals lie in $(U,\infty)$.  Define the limiting late-clock mass
\begin{equation}
  \overline\nu(U)=\int_{(0,1]}e^{-rU}\nu(\dd r).
  \label{eq:tail-mass}
\end{equation}
By dominated convergence, $\overline\nu(U)\downarrow0$.

\begin{lemma}[Slab law and finite-state spectral gap]
\label{lem:slab-law}
For every fixed partition,
\[
 p_{n,a}\xrightarrow{\Pp}p_a,
 \qquad
 \frac{N_{n,ab}}n\xrightarrow{\Pp}q_{ab}
\]
simultaneously in $a,b$.  There are deterministic $\eps_n\downarrow0$ and
events $\cG_n$ with $\Pp(\cG_n)\to1$ such that, on $\cG_n$:
\begin{enumerate}[label=(\roman*)]
\item all these convergences have error at most $\eps_n$, and every
      $m_{n,a}$ and $N_{n,ab}$ is bounded below by a positive constant times
      $n$;
\item if $q(\nu)<1$, then for every fixed $q_0\in(q(\nu),1)$ and all sufficiently large $n$,
\begin{equation}
 \norm{P_n}_{L^2_0(p_n)\to L^2_0(p_n)}\le q_0;
 \label{eq:finite-gap}
\end{equation}
\item if $S$ is a partition endpoint and $J_b\subset[0,A(S)]$, then
\begin{equation}
  P_{n,ab}\le 2M_Sp_{n,b}
  \quad\text{for every }a,
  \qquad M_S=\frac1{B(S)};
  \label{eq:inner-column}
\end{equation}
\item for every partition endpoint $U$,
\begin{equation}
  p_n(D(U))\le \overline\nu(U)+\eps_n.
  \label{eq:finite-tail-mass}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For a fixed time cell $I_b=(u,v]$, the indicators
$\one_{\{T_{n,i}\in I_b\}}$ are independent and have means
$e^{-r_{n,i}u}-e^{-r_{n,i}v}$.  Kolmogorov's maximal inequality gives
\[
 \max_{k\le n}\left|\sum_{i\le k}
 \left(\one_{\{T_{n,i}\in I_b\}}
       -\Ee\one_{\{T_{n,i}\in I_b\}}\right)\right|=o_{\Pp}(n).
\]
Weak convergence of the marked empirical measures gives, uniformly in
$x\in[0,1]$,
\[
 \frac1n\sum_{i\le nx}\Ee\one_{\{T_{n,i}\in I_b\}}
 \longrightarrow
 \int_0^x\int
  (e^{-ru}-e^{-rv})\eta_z(\dd r)\dd z.
\]
This proves the slab-size limit and convergence of the endpoints of
$Q_{n,a}/n$ to those of $J_a$.  Evaluating the same uniform partial-sum limit
at those random endpoints yields
\[
 \frac{N_{n,ab}}n\longrightarrow
 \int_{J_a}\int(e^{-rt_{b-1}}-e^{-rt_b})\eta_x(\dd r)\dd x=q_{ab}.
\]
The last equality follows by integrating \eqref{eq:marked-kernel} over $J_b$
and using $y=A(t)$.

The matrix $P$ is the compression of $K_\eta$ to functions constant on the
partition cells $J_a$.  Conditional expectation is a contraction, so
Lemma~\ref{lem:channel-domination} gives
$\norm{P}_{L^2_0(p)\to L^2_0(p)}\le q(\nu)$.  Entrywise convergence of the
conjugated finite matrices
$D_{p_n}^{1/2}P_nD_{p_n}^{-1/2}$ proves \eqref{eq:finite-gap}.

If $y\le A(S)$, then $\tau(y)\le S$ and
\[
 \rho(x,y)=\frac{g_x(\tau(y))}{B(\tau(y))}
 \le\frac1{B(S)}=M_S,
\]
because $0<r\le1$ and $B$ is decreasing.  Hence
$P_{ab}\le M_Sp_b$, and entrywise convergence gives
\eqref{eq:inner-column}.  Finally,
\[
 p_n(D(U))=\frac1n\sum_{i=1}^n\one_{\{T_{n,i}>U\}}
 \xrightarrow{\Pp}\int e^{-rU}\nu(\dd r)=\overline\nu(U).
\]
Since the partition is finite, all statements can be placed on one sequence of
events $\cG_n$ with deterministic errors $\eps_n\downarrow0$.
\end{proof}

\subsection{Conditional permanental matchings}

Condition on the complete slab data: the sets $H_{n,a}$, the rank intervals
$Q_{n,a}$, and the ordered but unlabeled clock values
\[
 s_{a,1}<\cdots<s_{a,m_{n,a}}
\]
in every slab, including the tail slab.  The tail row will never be assigned a
flatness estimate; conditioning on its ordered values is used only for exact
residual factorization.  Write
$Q_{n,a}=\{q_{a,1}<\cdots<q_{a,m_{n,a}}\}$ and define
$\phi_a:H_{n,a}\to[m_{n,a}]$ by
$\sigma_n(i)=q_{a,\phi_a(i)}$.  For a bijection $\phi$,
independence of the exponential densities gives
\begin{equation}
 \Pp(\phi_a=\phi\mid\text{slab data})
 =\frac{\prod_{i\in H_{n,a}}e^{-r_{n,i}s_{a,\phi(i)}}}
 {\operatorname{per}(e^{-r_{n,i}s_{a,j}})_{i,j}}.
 \label{eq:permanental-row}
\end{equation}
The row matchings are conditionally independent.

\begin{lemma}[Residual permanental factorization]
\label{lem:residual-factorization}
After conditioning on any compatible partial collection of exposed matching
edges, delete the exposed source and target vertices in each row.  The remaining
row matchings are conditionally independent, and each has the permanental law
\eqref{eq:permanental-row} on its residual submatrix.
\end{lemma}

\begin{proof}
The conditional density is a product over rows and, within a row, a product
over matching edges.  Conditioning on fixed edges removes their constant
factors and restricts the normalization to bijections of the remaining rows and
columns, whose sum is the corresponding permanent.
\end{proof}

\begin{lemma}[Hereditary flatness]
\label{lem:flatness}
Let $A=(a_{ij})$ be a positive $m\times m$ matrix satisfying
\[
 e^{-\epsilon}\le a_{ij}/a_{ik}\le e^\epsilon
\]
for every row $i$ and columns $j,k$.  Under the permanental matching law
proportional to $\prod_i a_{i,\phi(i)}$, after conditioning on an arbitrary
partial matching, every remaining edge probability lies in
\[
  [e^{-2\epsilon}/s,e^{2\epsilon}/s],
\]
where $s$ rows and columns remain.  For a clock slab of width at most $h$ this
holds with
\begin{equation}
  \beta=2h.
  \label{eq:beta}
\end{equation}
\end{lemma}

\begin{proof}
Work in the current residual submatrix.  For two remaining columns $j,k$,
\[
 \frac{\Pp(\phi(i)=j)}{\Pp(\phi(i)=k)}
 =\frac{a_{ij}\operatorname{per}A_{-i,-j}}
       {a_{ik}\operatorname{per}A_{-i,-k}}.
\]
Map each term of the first minor to a term of the second by locating the row
sent to $k$ and sending that row to $j$.  Corresponding products differ by a
factor in $[e^{-\epsilon},e^\epsilon]$; the displayed prefactor contributes the
same range.  Thus pairwise edge-probability ratios lie in
$[e^{-2\epsilon},e^{2\epsilon}]$, and the individual bounds follow because the
$s$ probabilities sum to one.  In a slab,
$e^{-h}\le e^{-r_{n,i}(s_j-s_k)}\le e^h$.
\end{proof}

\begin{lemma}[Predictable exposure]
\label{lem:predictable-exposure}
Suppose that before each new edge is exposed, its source is measurable with
respect to the slab data and all previously exposed edges.  Conditional on the
current filtration, its target has the one-edge marginal of the residual
permanental matching.  If $s$ targets remain in a finite slab, each target has
conditional probability in
\[
  [e^{-\beta}/s,e^\beta/s].
\]
If one distinguished target is forbidden, each of the other $s-1$ targets has
conditional probability in
$[e^{-\beta}/(s-1),e^\beta/(s-1)]$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:residual-factorization} before the new edge is revealed and
then Lemma~\ref{lem:flatness}.  Conditioning away from a distinguished target
renormalizes the other probabilities without changing their pairwise ratios.
\end{proof}

\subsection{A universal contraction for late rows}

The following elementary inequality replaces every global Hilbert--Schmidt
estimate.

\begin{lemma}[Markov contraction of a row block]
\label{lem:row-block-contraction}
Let $P$ be a finite stochastic matrix with positive stationary probability
vector $p$.
For any set $D$ of row states, put
\[
  s_b=\sum_{a\in D}p_aP_{ab}.
\]
Then
\begin{equation}
  \sum_b\frac{s_b^2}{p_b}\le p(D).
  \label{eq:row-block-contraction}
\end{equation}
\end{lemma}

\begin{proof}
Stationarity gives $0\le s_b\le p_b$, and stochasticity gives
$\sum_b s_b=p(D)$.  Therefore
\[
 \sum_b\frac{s_b^2}{p_b}\le\sum_b s_b=p(D).
\]
\end{proof}

\begin{remark}
The estimate is exact at finite $n$, requires no reversibility, and remains
valid when the limiting kernel is not Hilbert--Schmidt.  For the ordered
Sukhatme coupling $r(x)=x$, with $\nu(\dd r)=\dd r$ on $(0,1)$, the squared
Hilbert--Schmidt integral truncated at clock time $T$ satisfies
\begin{align*}
 \int_0^1\int_0^{A(T)}\rho(x,y)^2\dd y\dd x
 &=\int_0^T
   \frac{\int_0^1r^2e^{-2rt}\dd r}{B_\nu(t)}\dd t\\
 &=\frac14\log T+O(1),\qquad T\to\infty.
\end{align*}
Indeed, $B_\nu(t)=(1-(1+t)e^{-t})/t^2$, and the integrand in the time
integral is $1/(4t)+O(e^{-t})$ as $t\to\infty$.  The decreasing ordered
coupling gives the same integral by reflection.  Thus the limiting kernel is
not Hilbert--Schmidt, while Lemma~\ref{lem:row-block-contraction} still controls
late rows by the square root of their total mass.
\end{remark}

\subsection{A relative-prefix estimate}

We use the following adaptive sampling lemma.  It is included to make the
regeneration argument self-contained.

\begin{lemma}[Relative prefix law]
\label{lem:relative-prefix}
Fix $d\ge1$ and $c_*>0$.  There are absolute constants
$\beta_0>0$, $C<\infty$, and deterministic sequences
$\chi_m\downarrow0$, $\pi_m\downarrow0$, depending only on $d,c_*$, with the
following property.  Partition $m$ targets into $d$ categories of sizes
$m_1,\ldots,m_d$, where $m_b\ge c_*m$.  Select targets sequentially without
replacement in an arbitrary predictable adaptive source order.  Suppose that,
whenever $s$ targets remain, every individual remaining target has conditional
selection probability in
\[
  [e^{-\beta}/s,e^\beta/s],
  \qquad 0\le\beta\le\beta_0.
\]
If $X_b(r)$ is the number of category-$b$ targets among the first $r$
selections, then
\begin{equation}
 \Pp\left(
 \max_{b\le d}\max_{0\le r\le m}
 \frac{|X_b(r)-rm_b/m|}{m_b}>C\beta+\chi_m
 \right)\le\pi_m.
 \label{eq:relative-prefix}
\end{equation}
The conclusion is unchanged, after harmless modification of the constants, if
a fixed number of distinguished targets is deleted or forbidden.
\end{lemma}

\begin{proof}
Fix one category and write
\[
 N_r=m_b-X_b(r),\qquad s_r=m-r.
\]
If $Y_{r+1}$ indicates that the next target lies in this category, then
\begin{equation}
 \Ee(Y_{r+1}\mid\mathscr F_r)
 \in\left[e^{-\beta}\frac{N_r}{s_r},
          e^\beta\frac{N_r}{s_r}\right].
 \label{eq:prefix-drift-prob}
\end{equation}
Set $a_m=m_b^{2/3}$ and stop when $N_r<a_m$ or $s_r<a_m$.  Before that time
put $Z_r=\log(N_r/s_r)$.  Taylor expansion gives
\[
 \left|\Ee(Z_{r+1}-Z_r\mid\mathscr F_r)\right|
 \le C\frac\beta{s_r}
    +C\left(\frac1{s_r^2}+\frac1{s_rN_r}\right),
\]
and the conditional variance of the centered increment is at most
$C/(s_rN_r)$.  Since $m_b\ge c_*m$,
\[
 \sum_{r<\tau}\frac1{s_rN_r}
 \le C_{c_*}\frac{1+\log m}{m^{2/3}}=:v_m.
\]
Doob's $L^2$ maximal inequality shows that, outside an event of probability
$O(v_m^{1/2})$, the stopped martingale part is uniformly
$O(v_m^{1/4})$.  Summing the drift and writing $u=s_r/m$ yields
\[
 e^{-\eta_m}u^{1+C\beta}
 \le\frac{N_r}{m_b}
 \le e^{\eta_m}u^{1-C\beta},
 \qquad
 \eta_m=O(v_m^{1/4}+v_m).
\]
Choose $\beta_0\le\log 2$ so that $C\beta_0\le1/2$.  The elementary bound
\[
 \sup_{0\le u\le1}|u^{1+a}-u|\le C|a|,
 \qquad |a|\le1/2,
\]
then gives
\[
 \left|\frac{N_r}{m_b}-\frac{s_r}{m}\right|
 \le C\beta+o(1)
\]
uniformly before the stopping time.

If $s_\tau<a_m$, then $s_{\tau-1}<a_m+1$, so the upper power bound
at $\tau-1$ forces $N_\tau/m_b=o(1)$.  If instead $N_\tau<a_m$,
then $N_{\tau-1}<a_m+1$, and the lower power bound at $\tau-1$ forces
$s_\tau/m=o(1)$.  Both normalized
remaining counts are nonincreasing after $\tau$, so the same estimate holds for
all later prefixes.  A union bound over the fixed number of categories proves
\eqref{eq:relative-prefix}.  Deleting or forbidding finitely many targets
changes all relevant counts by $O(1)$ only.
\end{proof}

In all later applications the fixed mesh is chosen so that
$\beta=2h\le\beta_0$.

\section{Scale-sensitive orbit balance}
\label{sec:orbit-balance}

A residual history $\cH$ consists of the slab data, all roots selected so far,
and the matching edges in a collection of fully exposed and deleted cycles; it
contains no additional information about unexposed row matchings.  Let
$R\subset[n]$ be the remaining vertex set, $N=|R|$, and $r=N/n$.  Put
\[
 m_a^R=|H_{n,a}\cap R|,
 \qquad
 N_{ab}^R=|Q_{n,a}\cap H_{n,b}\cap R|.
\]
For every deleted cycle $C$ and every slab $a$,
\begin{equation}
 |C\cap H_{n,a}|=|C\cap Q_{n,a}|,
 \label{eq:cycle-row-balance}
\end{equation}
because $\sigma_n$ maps the first set bijectively onto the second.  Hence
$m_a^R=|Q_{n,a}\cap R|$.

Fix a partition endpoint $U$.  A history is $(U,\delta,\xi)$-regular if
$N\ge\xi n$, $0\le\delta<1/4$, and, for every row contained in $[0,U]$ and
every target state $b$,
\begin{equation}
 \left|\frac{m_a^R}{r m_{n,a}}-1\right|\le\delta,
 \qquad
 \left|\frac{N_{ab}^R}{rN_{n,ab}}-1\right|\le\delta.
 \label{eq:regular-history}
\end{equation}
The initial history is $(U,0,1)$-regular.

An admissible exploration reveals one outgoing edge at a time, with the next
source measurable before the edge is exposed.  We allow a fixed number of
distinguished targets to be forbidden.  Lemma~\ref{lem:predictable-exposure}
applies to every actual cycle exploration and every root-avoiding exploration
below.

Consider an injective path segment $v_0,\ldots,v_\ell$, allowing
$v_\ell=v_0$ only at a terminal closing step.  Put
\[
 R_a(\ell)=\#\{0\le j<\ell:v_j\in H_{n,a}\},
\]
and
\[
 R_{ab}(\ell)=\#\{0\le j<\ell:
 v_j\in H_{n,a},\ v_{j+1}\in H_{n,b}\}.
\]
The deterministic flow identity is
\begin{equation}
 R_b(\ell)-\sum_aR_{ab}(\ell)
 =\one_{\{v_0\in H_{n,b}\}}-
  \one_{\{v_\ell\in H_{n,b}\}}.
 \label{eq:flow-identity}
\end{equation}

\begin{lemma}[Scale-sensitive orbit balance]
\label{lem:orbit-balance}
Fix partition endpoints $0<S<U\le T$, $\xi>0$, and
$0\le\delta<1/4$.  There are deterministic $\chi_n,\pi_n\downarrow0$ such
that, on $\cG_n$, uniformly over every $(U,\delta,\xi)$-regular history and
every admissible exploration, with conditional probability at least
$1-\pi_n$ the following statements hold simultaneously at every defined
prefix length $\ell\ge1$.

For every row $a$ contained in $[0,U]$ and every target state $b$,
\begin{equation}
 \left|R_{ab}(\ell)-\frac{R_a(\ell)}{m_a^R}N_{ab}^R\right|
 \le(C\beta+\chi_n)N_{ab}^R.
 \label{eq:row-prefix}
\end{equation}
Define
\begin{equation}
 \Delta_n(U,\delta,h)
 =\delta+\beta+\chi_n+\sqrt{p_n(D(U))}.
 \label{eq:Delta}
\end{equation}
There is a nondecreasing function $M_\nu(t)$ tending to zero at zero and
a deterministic $\kappa_n=\kappa_n(\cJ)\to0$ for the fixed partition.
Write
\[
 \mathcal E_n(U,\delta,h)=M_\nu\bigl(\Delta_n(U,\delta,h)+\kappa_n\bigr).
\]
The function is independent of the marked arrangement, the cutoffs and the
partition. When $q(\nu)<1$ one may take $M_\nu(t)=t$ and $\kappa_n=0$,
with constants depending on $q(\nu)$. For every inner state $b$ with $J_b\subset[0,A(S)]$,
\begin{equation}
 \left|\frac{R_b(\ell)}{\ell p_{n,b}}-1\right|
 \le C_{S,\xi}\frac n\ell\mathcal E_n(U,\delta,h)
      +\frac{C_{\cJ}}\ell.
 \label{eq:scale-sensitive-balance}
\end{equation}
In particular, for every fixed $\lambda>0$, the right-hand side is
$C_{S,\xi,\lambda}\mathcal E_n+o(1)$ uniformly for $\ell\ge\lambda n$.
\end{lemma}

\begin{proof}
On $\cG_n$, every cell in the fixed finite partition has size bounded below by
a positive constant times $n$.  Regularity gives the same bound for the
residual cells.  Apply Lemmas~\ref{lem:predictable-exposure} and
\ref{lem:relative-prefix} row by row, extending the queried source sequence
predictably after the orbit ends if necessary.  A finite union bound gives
\eqref{eq:row-prefix} with sequences $\chi_n,\pi_n$ uniform over all stated
histories and explorations.

Suppress $\ell$ and put
\[
 P=P_n,
 \qquad v_a=R_a/(np_{n,a})-\ell/n,
 \qquad E_{ab}=R_{ab}-R_aP_{ab}.
\]
For $a\notin D(U)$, regularity and \eqref{eq:row-prefix} give
\begin{equation}
 |E_{ab}|\le C(\delta+\beta+\chi_n)N_{n,ab}.
 \label{eq:good-row-error}
\end{equation}
For $a\in D(U)$, injectivity gives
$0\le R_{ab}\le N_{n,ab}$ and
$0\le R_aP_{ab}\le N_{n,ab}$, hence
\begin{equation}
 |E_{ab}|\le N_{n,ab}.
 \label{eq:bad-row-error}
\end{equation}
Let
\[
 G_b=\sum_{a\notin D(U)}E_{ab},
 \qquad H_b=\sum_{a\in D(U)}E_{ab}.
\]
Since $\sum_aN_{n,ab}=np_{n,b}$,
\begin{equation}
 \norm{G/(n p_n)}_{L^2(p_n)}
 \le C(\delta+\beta+\chi_n).
 \label{eq:good-L2}
\end{equation}
For the bad rows, \eqref{eq:bad-row-error} and
Lemma~\ref{lem:row-block-contraction} give
\begin{align}
 \sum_b\frac{H_b^2}{m_{n,b}}
 &\le n\sum_b
 \frac{(\sum_{a\in D(U)}p_{n,a}P_{n,ab})^2}{p_{n,b}}
 \le n p_n(D(U)).
 \label{eq:bad-L2-raw}
\end{align}
Consequently
\begin{equation}
 \norm{H/(n p_n)}_{L^2(p_n)}
 \le\sqrt{p_n(D(U))}.
 \label{eq:bad-L2}
\end{equation}

Let $d_b$ be the right-hand side of \eqref{eq:flow-identity}; it has at most
two nonzero coordinates of absolute value at most one. Injectivity gives
$0\le R_a\le np_{n,a}$, so $\norm v_\infty\le1$, even for a short prefix,
and $\sum_a p_{n,a}v_a=0$. Dividing the flow identity by $np_{n,b}$ and
using stationarity gives, with $e_b=(d_b+G_b+H_b)/n$,
\begin{equation}
 v-P_n^*v=e/p_n,\qquad
 \norm{e/p_n}_{L^2(p_n)}\le C\Delta_n+C_{\cJ}/n.
 \label{eq:resolvent}
\end{equation}
Here $C$ is absolute. For the fixed partition, on $\cG_n$ the ratios
$p_{n,a}/p_a$ tend uniformly to one and the entries of $P_n^*$ tend uniformly
to $(P^*)_{ba}=q_{ab}/p_b$. These errors admit deterministic bounds tending
to zero by Lemma~\ref{lem:slab-law}. Center $w=v-\sum_a p_av_a$ in $L^2(p)$.
The subtracted constant is bounded by $\sum_a|p_{n,a}-p_a|$, so that
$\norm w_\infty\le2$ for large $n$. Under identification with cellwise
constant functions on the $J_a$, $P^*w=\Pi K_\eta^*w$, since both have
value $\sum_a q_{ab}w_a/p_b$ on cell $b$. Both adjoint matrices preserve
constants. Applying \eqref{eq:resolvent}, comparing the two norms by a factor
at most two, and using $\norm v_\infty\le1$ to compare the matrices, we obtain
\[
 \norm{w-P^*w}_{L^2(p)}\le C_0(\Delta_n+\kappa_n).
\]
Here $C_0$ is absolute. One can take $\kappa_n$ to dominate $C_{\cJ}/n$,
$\sum_a|p_{n,a}-p_a|$, and
$\max_b\sum_a|(P_n^*-P^*)_{ba}|$ on $\cG_n$. Thus Lemma~\ref{lem:bounded-stability}
and comparison back to $L^2(p_n)$ give
\begin{equation}
 \norm v_{L^2(p_n)}
 \le 2\Omega_\nu(C_0(\Delta_n+\kappa_n))+2\kappa_n.
 \label{eq:u-L2}
\end{equation}
We may take $M_\nu(t)=t+\Omega_\nu(C_0t)$. If $q(\nu)<1$, apply
\eqref{eq:finite-gap} directly to the centered $v$ in \eqref{eq:resolvent}.
This gives $\norm v_{L^2(p_n)}\le(1-q_0)^{-1}(C\Delta_n+C_{\cJ}/n)$
and proves the claimed linear choice.

For $b$ below $S$, stationarity and \eqref{eq:inner-column} give
$\sum_a p_{n,a}(P_{n,ab}/p_{n,b})^2\le2M_S$. Thus
$|(P_n^*v)_b|\le\sqrt{2M_S}\norm v_{L^2(p_n)}$. The good rows contribute
at most $C(\delta+\beta+\chi_n)$ to $|e_b|/p_{n,b}$ by
\eqref{eq:good-row-error}. The late rows contribute at most
$2M_Sp_n(D(U))$ by \eqref{eq:bad-row-error} and \eqref{eq:inner-column}.
The two path endpoints cost at most $C_{\cJ}/n$. Adding these estimates yields
\[
 |v_b|\le C_{S,\xi}\mathcal E_n(U,\delta,h)+C_{\cJ}/n.
\]
Multiplying by $n/\ell$ gives \eqref{eq:scale-sensitive-balance}.
\end{proof}

\section{Rooted cycles and regeneration}
\label{sec:rooted}

For a vertex $v$, let $c(v)$ be the row index for which $v\in Q_{n,c(v)}$.
An orbit can hit $v$ only when its current source lies in $H_{n,c(v)}$.

\subsection{Root avoidance}

\begin{lemma}[Root-avoiding change of measure]
\label{lem:root-avoiding}
Fix a residual history $\cH$ and a distinguished remaining target $v$.
Explore the path from $v$.  At each step, use the original residual one-edge
kernel conditional on the complete exposed history.  At its $j$th opportunity
to hit $v$, indexed from zero, let $\lambda_j$ be that kernel's probability of
selecting $v$.  Define the auxiliary law $\Pp^\circ$ by conditioning each such
transition away from $v$, and stopping if no allowed target remains.

Let $\tau^\circ$ be the number of nonclosing edges completed before this
stopping time.  On $\{\tau^\circ\ge k\}$, let $S(k)$ be the number of closure
opportunities among the first $k$ completed edges, and define
\begin{equation}
 W_k=
 \begin{cases}
  \displaystyle\prod_{j=0}^{S(k)-1}(1-\lambda_j),
       &\tau^\circ\ge k,\\[1ex]
  0,   &\tau^\circ<k.
 \end{cases}
 \label{eq:root-survival-weight}
\end{equation}
Then
\begin{equation}
 \Pp(|\cC(v)|>k\mid\cH,v)
 =\Ee^\circ W_k.
 \label{eq:root-rn}
\end{equation}
If the closure row $c(v)$ is a finite clock slab of width at most $h$ and
initially has $m$ available targets, including $v$, then, while defined,
\begin{equation}
 \frac{e^{-\beta}}{m-j}\le\lambda_j\le
 \frac{e^\beta}{m-j}.
 \label{eq:root-hazard}
\end{equation}
\end{lemma}

\begin{proof}
At a closure opportunity with $\lambda_j<1$, the original transition law is a
mixture of an atom of mass $\lambda_j$ at $v$ and the avoid-$v$ law of mass
$1-\lambda_j$.  Multiplying these sequential Radon--Nikodym factors along
each auxiliary prefix of length $k$ and summing over prefixes proves
\eqref{eq:root-rn}.  Histories stopped before completing $k$ edges contribute
zero.  A previously visited non-root vertex cannot be the first repeat because
its target column was consumed when the path first entered it.  Before the
$j$th opportunity, exactly $j$ non-root targets have been removed from the
closure row.  When that row has width at most $h$,
Lemma~\ref{lem:predictable-exposure} gives \eqref{eq:root-hazard}.
\end{proof}

\begin{lemma}[Harmonic product]
\label{lem:harmonic-product}
Fix $\zeta\in(0,1)$.  Uniformly for $c\in[1/2,2]$, integers $m\ge1$, and
$0\le s\le(1-\zeta)m$,
\begin{equation}
 \prod_{j=0}^{s-1}\left(1-\frac c{m-j}\right)
 =(1-s/m)^c\{1+O_\zeta(m^{-1})\},
 \label{eq:harmonic-product}
\end{equation}
whenever all factors are nonnegative.  Also, uniformly for
$x\in[\zeta,1-\zeta]$ and $|a|\le1/2$,
\[
 |(1-x)^{1+a}-(1-x)|\le C_\zeta|a|.
\]
\end{lemma}

\begin{proof}
First suppose $m\ge4/\zeta$, so all factors are uniformly positive.
Expand the logarithm.  Since $m-j\ge\zeta m$,
\[
 \sum_{j<s}\log\left(1-\frac c{m-j}\right)
 =-c\sum_{j<s}\frac1{m-j}+O_\zeta(m^{-1}),
\]
and the harmonic sum equals
$\log(m/(m-s))+O_\zeta(m^{-1})$.  For the finitely many smaller $m$, the ratio of the product to
$(1-s/m)^c$ is bounded uniformly by a constant depending on $\zeta$,
since $1-s/m\ge\zeta$; enlarging the error constant covers zero factors too.
The second assertion follows from the mean-value theorem in the exponent.
\end{proof}

\subsection{A uniform residual fraction}

\begin{proposition}[Uniform conditional residual fraction]
\label{prop:uniform-root-fraction}
Fix partition endpoints $0<S<U\le T$, $\xi>0$,
$\zeta\in(0,1/2)$, and $0\le\delta<1/4$.  On $\cG_n$, let $\cH$ be a
$(U,\delta,\xi)$-regular history.  Choose a root uniformly from its $N$
remaining vertices, independently of the unexposed matchings, and let $L$ be
the root-cycle length.  Uniformly over all such histories,
\begin{align}
 &\sup_{x\in[\zeta,1-\zeta]}
 \left|\Pp\left(\left.\frac LN\le x\right|\cH\right)-x\right|
 \notag\\
 &\qquad\le
 C_{S,\xi,\zeta}\mathcal E_n(U,\delta,h)
 +\xi^{-1}p_n(D(S))+\pi_n+\frac{C_{\cJ,\xi,\zeta}}n.
 \label{eq:root-cdf}
\end{align}
\end{proposition}

\begin{proof}
Let $v$ be the uniform root and $C=c(v)$.  By
\eqref{eq:cycle-row-balance},
\[
 \Pp(C=a\mid\cH)=\frac{|Q_{n,a}\cap R|}{N}=\frac{m_a^R}{N}.
\]
Therefore
\begin{equation}
 \Pp(C\in D(S)\mid\cH)
 \le\frac{np_n(D(S))}{N}\le\xi^{-1}p_n(D(S)).
 \label{eq:closure-tail}
\end{equation}
Work henceforth on $C\notin D(S)$.  Put $m=m_C^R$ and $p_C=p_{n,C}$.
Regularity gives
\begin{equation}
 \frac{m}{Np_C}=1+O(\delta).
 \label{eq:closure-size}
\end{equation}
For the fixed partition, $p_C$ is bounded below over inner rows, so
$m\ge c_{\cJ,S}\xi n$.

First exclude premature termination of the avoid-$v$ exploration.  If it stops
after $r$ edges because only $v$ remains in the closure row, then
$R_C(r)=m-1$.  On the simultaneous event of
Lemma~\ref{lem:orbit-balance},
\[
 \left|\frac{m-1}{rp_C}-1\right|
 \le C_S\frac nr\mathcal E_n+\frac{C_{\cJ}}r.
\]
Multiplying by $r/N$ and using \eqref{eq:closure-size} gives
\begin{equation}
 |1-r/N|\le C_{S,\xi}\mathcal E_n+O_{\cJ,\xi}(n^{-1}).
 \label{eq:no-premature}
\end{equation}
If the right-hand side is at least $\zeta/2$, a larger constant depending
on $\zeta$ makes \eqref{eq:root-cdf} trivial. Otherwise this excludes
termination before $(1-\zeta)N$ edges. For large $n$, $m\ge2$, so termination
at zero edges cannot occur.

Fix $x\in[\zeta,1-\zeta]$ and $k=\lfloor xN\rfloor$.  On the simultaneous
event above, $S(k)=R_C(k)$.  Lemma~\ref{lem:orbit-balance} and
\eqref{eq:closure-size} give
\begin{equation}
 \sup_{x\in[\zeta,1-\zeta]}
 \left|\frac{S(\lfloor xN\rfloor)}m-x\right|
 \le C_{S,\xi,\zeta}\mathcal E_n+O_{\cJ,\xi,\zeta}(n^{-1})
 \label{eq:closure-opportunities}
\end{equation}
except on conditional probability at most $\pi_n$.

Indeed, writing $m=Np_C(1+\theta)$ with $|\theta|\le\delta$ and
$v_C(k)=R_C(k)/(np_C)-k/n$, one has
\[
 \left|\frac{S(k)}m-x\right|
 \le\frac{4}{3}\bigl(\delta+\xi^{-1}|v_C(k)|\bigr)+\frac1N.
\]
Here $m/(np_C)\ge3\xi/4$ and $|k/N-x|\le1/N$. When the resulting
uniform bound exceeds
$\zeta/2$, the same trivial bound applies. Otherwise $S(k)\le(1-\zeta/2)m$.

On this event, the weight $W_k$ in Lemma~\ref{lem:root-avoiding} is squeezed between the
two harmonic products with $c=e^\beta$ and $c=e^{-\beta}$.  Since the mesh is
chosen with $\beta$ small, Lemma~\ref{lem:harmonic-product} and
\eqref{eq:closure-opportunities} show that both differ from $1-x$ by the
principal error in \eqref{eq:root-cdf}.  Average under $\Pp^\circ$, use the
trivial bound on the exceptional event, and add \eqref{eq:closure-tail}.
\end{proof}

\subsection{Deletion stability}

\begin{lemma}[Deletion of an interior macroscopic cycle]
\label{lem:deletion-stability}
Fix partition endpoints $0<V<U\le T$, $\xi>0$,
$\zeta\in(0,1/2)$, and $0\le\delta<1/4$.  On $\cG_n$, start from a
$(U,\delta,\xi)$-regular history and expose the cycle of a uniform residual
root.  Let $N$ and $L$ be the residual size and cycle length.  There is a
constant $C=C(V,\xi,\zeta)$ such that
\begin{align}
 &\Pp\Bigl(
 \zeta N\le L\le(1-\zeta)N,\ 
 \text{the post-deletion history is not }
 (V,\delta',\zeta\xi)\text{-regular}
 \mid\cH\Bigr)
 \le\pi_n,
 \label{eq:deletion-joint}
\end{align}
where
\begin{equation}
 \delta'=C\mathcal E_n(U,\delta,h)+\frac{C_{\cJ,\xi,\zeta}}n.
 \label{eq:deletion-error}
\end{equation}
The assertion is used only when $\delta'<1/4$.
\end{lemma}

\begin{proof}
Let $d_a$ be the number of vertices of the exposed cycle in $H_{n,a}$ and
$d_{ab}$ the number of its edges from $H_{n,a}$ to $H_{n,b}$.  The event in
Lemma~\ref{lem:orbit-balance} is simultaneous over all prefix lengths and may
therefore be evaluated at the random closing time without conditioning on
$L$.  On $\zeta N\le L\le(1-\zeta)N$, apply
\eqref{eq:scale-sensitive-balance} with inner cutoff $V$ and $\ell=L$ to get
\[
 \frac{d_a}{Lp_{n,a}}
 =1+O_{V,\xi,\zeta}(\mathcal E_n)+O_{\cJ,\xi,\zeta}(n^{-1})
\]
for every row below $V$.  Since
$m_a^R=Np_{n,a}(1+O(\delta))$,
\begin{equation}
 \frac{d_a}{m_a^R}
 =\frac LN+O_{V,\xi,\zeta}(\mathcal E_n)+O_{\cJ,\xi,\zeta}(n^{-1}).
 \label{eq:deleted-row-fraction}
\end{equation}
Explicitly, the occupation bound is
$|d_a/(np_{n,a})-L/n|\le C_{V,\xi}\mathcal E_n+C_{\cJ}/n$.
Dividing by $m_a^R/(np_{n,a})\ge3\xi/4$ incurs a factor at most
$4/(3\xi)$, and centering at $L/N$ costs at most $4\delta/3$.
The row-prefix estimate at the same closing time gives
\[
 d_{ab}=\frac{d_a}{m_a^R}N_{ab}^R
        +O((\beta+\chi_n)N_{ab}^R),
\]
so
\begin{equation}
 d_{ab}=\frac LN N_{ab}^R
 +\bigl\{O_{V,\xi,\zeta}(\mathcal E_n)
          +O_{\cJ,\xi,\zeta}(n^{-1})\bigr\}N_{ab}^R.
 \label{eq:deleted-cell-fraction}
\end{equation}
Writing either deleted fraction as $L/N+e$ and its pre-deletion
regularity factor as $1+\theta$, the post-deletion factor is
$(1+\theta)(1-e/(1-L/N))$. Its error is bounded by
$\delta+5|e|/(4\zeta)$. The quantity $d_{ab}$ is exactly the number of targets removed from
$Q_{n,a}\cap H_{n,b}$.  Equations
\eqref{eq:deleted-row-fraction}--\eqref{eq:deleted-cell-fraction}, together
with $1-L/N\ge\zeta$, prove regularity of the residual history with error
\eqref{eq:deletion-error}.  Residual factorization remains valid by
Lemma~\ref{lem:residual-factorization}.
\end{proof}

\section{The regeneration induction}
\label{sec:regeneration}

Define residual fractions
\begin{equation}
 V_{n,j}=\frac{\widetilde L_{n,j}}
 {n-\widetilde L_{n,1}-\cdots-\widetilde L_{n,j-1}},
 \label{eq:residual-fractions}
\end{equation}
with $V_{n,j}=0$ after exhaustion.

\begin{lemma}[Conditional CDF test]
\label{lem:cdf-test}
Let $W\in[0,1]$, let $\mathscr F$ be a sigma-field, and suppose
\[
 \sup_{x\in[a,b]}|\Pp(W\le x\mid\mathscr F)-x|\le\eta
 \quad\text{a.s.},
 \qquad 0<a<b<1.
\]
Then
\[
 \Pp(W\notin[a,b]\mid\mathscr F)\le a+(1-b)+2\eta.
\]
If $f$ is absolutely continuous, supported in $[a,b]$, and vanishes at the
endpoints, then
\[
 \left|\Ee(f(W)\mid\mathscr F)-\int_0^1f(u)\dd u\right|
 \le\eta\int_a^b|f'(u)|\dd u.
\]
\end{lemma}

\begin{proof}
The endpoint estimate follows by evaluating the CDF bound at $a,b$.  The second
claim is conditional Stieltjes integration by parts.
\end{proof}

\begin{proposition}[Independent residual uniforms]
\label{prop:residual-uniforms}
For every fixed $k$,
\begin{equation}
  (V_{n,1},\ldots,V_{n,k})
  \Rightarrow(U_1,\ldots,U_k),
  \qquad U_j\stackrel{\mathrm{iid}}\sim\Unif(0,1).
  \label{eq:finite-uniforms}
\end{equation}
\end{proposition}

\begin{proof}
Fix $k$, an interior parameter $\zeta\in(0,1/4)$, and a target error
$\eta\in(0,1/16)$.  Put $\xi_*=\zeta^{k-1}$.  We describe the order of
choices, which is essential.

Choose $T_0$ with $\xi_*^{-1}\overline\nu(T_0)<\eta/8$ and put
$b_0=\eta/4$. With $T_j$ fixed, choose $C_j\ge1$ dominating the principal
coefficients of $\mathcal E_n$ in \eqref{eq:root-cdf} and
\eqref{eq:deletion-error} at inner cutoff $T_j$, residual lower bound
$\xi_*$, and parameter $\zeta$. These coefficients are independent of
the outer cutoff and partition. Choose $0<b_{j+1}<b_j$ such that
\[
 C_j M_\nu(4b_{j+1})<b_j/2,
\]
then choose $T_{j+1}>T_j$ with
$\sqrt{\overline\nu(T_{j+1})}<b_{j+1}/2$. This constructs all $k+1$
cutoffs. Choose $2h\le\min(\beta_0,b_k)$ and fix a single partition of
mesh at most $h$ through all cutoffs, with its tail cell. Finally take $n$
large enough on $\cG_n$ that $\chi_n+\kappa_n\le b_k$,
$\sqrt{p_n(D(T_i))}\le b_i$ for $1\le i\le k$, and
$\xi_*^{-1}p_n(D(T_0))\le\eta/4$. Use the explicit coefficient $\xi_*^{-1}$
from \eqref{eq:closure-tail} for the root tail. The finitely many additive
fixed-partition errors in each stage, including $\pi_n$, can now be made
less than $b_k/2$.

Explore from outer level $j+1$ to inner level $j$, in the order
$j=k-1,\ldots,0$. Initially the regularity error is zero. If the current
error satisfies $\delta\le b_{j+1}$, then
$\Delta_n+\kappa_n\le4b_{j+1}$. The conditional CDF error is bounded by
$b_j/2+\eta/4+b_k/2\le\eta$, since all root tails lie inside $D(T_0)$.
On an interior deletion the next regularity error is at most
$b_j/2+b_k/2\le b_j<1/4$, apart from the joint exceptional event in
\eqref{eq:deletion-joint}. This proves the induction with a modulus that
may approach zero arbitrarily slowly.

On the event
\begin{equation}
 \zeta\le V_{n,j}\le1-\zeta,
 \qquad 1\le j<r,
 \label{eq:interior-history}
\end{equation}
the residual size before stage $r$ is at least
$\zeta^{r-1}n\ge\xi_*n$.  Inductively, Lemma~\ref{lem:deletion-stability}
keeps the current history regular at the required outer cutoff, apart from a
conditional probability $O_k(\eta)$.  Proposition
\ref{prop:uniform-root-fraction} then gives
\begin{equation}
 \sup_{x\in[\zeta,1-\zeta]}
 \left|\Pp(V_{n,r}\le x\mid\mathscr F_{r-1})-x\right|
 \le C_k\eta
 \label{eq:stage-cdf}
\end{equation}
uniformly over every surviving regular history.

Let $f_1,\ldots,f_k$ be bounded Lipschitz functions on $[0,1]$.  Choose a
piecewise linear cutoff $\varphi_\zeta$ supported in
$[\zeta,1-\zeta]$ and equal to one on
$[2\zeta,1-2\zeta]$, and put $g_j=f_j\varphi_\zeta$.  Apply
Lemma~\ref{lem:cdf-test} to \eqref{eq:stage-cdf}, multiply successively by the
preceding factors, and use the joint-event form of
Lemma~\ref{lem:deletion-stability}.  Induction gives
\[
 \Ee\prod_{j=1}^kg_j(V_{n,j})
 =\prod_{j=1}^k\int_0^1g_j(u)\dd u+O_{f,k,\zeta}(\eta)+o_n(1).
\]
The endpoint part of Lemma~\ref{lem:cdf-test} gives
\[
 \limsup_{n\to\infty}\Pp\left(
 V_{n,j}\notin[2\zeta,1-2\zeta]
 \text{ for some }j\le k\right)
 \le4k\zeta+C_k\eta.
\]
Replace $g_j$ by $f_j$, then let $n\to\infty$, $\eta\downarrow0$, and
$\zeta\downarrow0$.  Products of bounded Lipschitz functions determine weak
convergence on $[0,1]^k$, proving \eqref{eq:finite-uniforms}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main-spectral}]
Put
\begin{equation}
 X_{n,j}=\frac{\widetilde L_{n,j}}n
 =V_{n,j}\prod_{i<j}(1-V_{n,i}),
 \qquad
 R_{n,k}=1-\sum_{j=1}^kX_{n,j}
 =\prod_{i=1}^k(1-V_{n,i}).
 \label{eq:stick-breaking-finite}
\end{equation}
Proposition~\ref{prop:residual-uniforms} and the continuous mapping theorem give
for every fixed $k$ the corresponding finite-dimensional $\GEM(1)$ limit,
including
\[
 R_{n,k}\Rightarrow\prod_{i=1}^k(1-U_i).
\]
Since $0\le R_{n,k}\le1$,
\begin{equation}
 \Ee R_{n,k}\longrightarrow2^{-k}.
 \label{eq:residual-expectation}
\end{equation}
Let $X_n=(X_{n,1},X_{n,2},\ldots)$ and let $X$ have the $\GEM(1)$ law.  If
$F:\ell^1\to\mathbb R$ is bounded and Lipschitz, truncation after $k$
coordinates gives
\[
 |\Ee F(X_n)-\Ee F(X)|
 \le\operatorname{Lip}(F)(\Ee R_{n,k}+2^{-k})
 +|\Ee F(X_n^{(k)})-\Ee F(X^{(k)})|.
\]
First let $n\to\infty$ and then $k\to\infty$.  The bounded-Lipschitz criterion
on the separable space $\ell^1$ proves \eqref{eq:gem-main}.

For nonnegative $\ell^1$ sequences, decreasing rearrangement is a contraction:
\[
 \norm{x^\downarrow-y^\downarrow}_1\le\norm{x-y}_1.
\]
This follows first for finite sequences by the two-point uncrossing inequality
and then by truncation.  The continuous mapping theorem proves
\eqref{eq:pd-main}.  The first residual fraction is the cycle length of a
uniform root divided by $n$, proving \eqref{eq:uniform-root-main}.

The argument was carried out along an arbitrary subsequence after extracting a
marked limit. The limit law is the same for every such refinement.
The subsequence principle therefore gives all three limits on the full sequence.
\end{proof}

\begin{corollary}[Power sums]
\label{cor:power-sums}
Under the hypotheses of Theorem~\ref{thm:main-spectral}, for every $s>1$,
\[
 \sum_{j\ge1}\left(\frac{L_{n,j}}n\right)^s
 \Rightarrow\sum_{j\ge1}P_j^s,
 \qquad (P_j)\sim\PD(1),
\]
and
\[
 \Ee\sum_{j\ge1}\left(\frac{L_{n,j}}n\right)^s\longrightarrow\frac1s.
\]
\end{corollary}

\begin{proof}
The power-sum functional is bounded and continuous on $\cS^\downarrow$.  A
size-biased pick $\widetilde P$ from a $\PD(1)$ partition is uniform on
$(0,1)$, and
\[
 \Ee(\widetilde P^{s-1}\mid(P_j))=\sum_jP_j^s.
\]
Hence the limiting expectation is
$\int_0^1u^{s-1}\dd u=1/s$.
\end{proof}

\section{Regularly varying spectral gaps}
\label{sec:rv-gap}

We prove Theorem~\ref{thm:rv-gap}.  Let
\[
  F(x)=\nu((0,x])
\]
be regularly varying at zero with index $\alpha>0$.  Define the truncated first
moment
\begin{equation}
  H(x)=\int_{(0,x]}r\nu(\dd r).
  \label{eq:H-first-moment}
\end{equation}
Integration by parts and Karamata's theorem give
\begin{equation}
  H(x)=xF(x)-\int_0^xF(u)\dd u
  \sim\frac{\alpha}{\alpha+1}xF(x)
  \qquad(x\downarrow0).
  \label{eq:H-asymptotic}
\end{equation}
Thus $H$ is regularly varying at zero with index $\alpha+1$.  Since
$B_\nu(t)=\int e^{-tr}\dd H(r)$, the Abelian theorem for Laplace--Stieltjes
transforms yields
\begin{equation}
  B_\nu(t)
  \sim \Gamma(\alpha+2)H(1/t)
  \sim \alpha\Gamma(\alpha+1)t^{-1}F(1/t)
  \qquad(t\to\infty).
  \label{eq:B-rv-asymptotic}
\end{equation}
These standard forms of Karamata's theorem are recorded in
\cite[Chapters~1 and~4]{BGT1987}.

Let $C=C_\nu$ and $Q=CC^*$ on $L^2(\nu)$.  A direct calculation gives the
symmetric Markov kernel
\begin{equation}
  R_\nu(r,s)=rs\int_0^\infty
  \frac{e^{-(r+s)t}}{B_\nu(t)}\dd t
  \label{eq:Rnu}
\end{equation}
relative to $\nu(\dd s)$.

\begin{lemma}[Dyadic kernel lower bound]
\label{lem:rv-kernel-lower}
Let
\[
 I_k=(2^{-k-1},2^{-k}],
 \qquad w_k=\nu(I_k).
\]
There are $K<\infty$ and $c>0$ such that, for every $k\ge K$, if $r,s$ lie in
the same shell $I_k$ or in the adjacent shells $I_k,I_{k-1}$, then
\begin{equation}
  R_\nu(r,s)\ge\frac{c}{w_k}.
  \label{eq:rv-shell-lower}
\end{equation}
Moreover,
\begin{equation}
  \frac{w_{k+1}}{w_k}\longrightarrow2^{-\alpha}.
  \label{eq:shell-ratio}
\end{equation}
\end{lemma}

\begin{proof}
Put $x=2^{-k}$.  Regular variation gives
\[
  w_k=F(x)-F(x/2)\sim(1-2^{-\alpha})F(x),
\]
which proves \eqref{eq:shell-ratio}.  By
\eqref{eq:B-rv-asymptotic} and the uniform convergence theorem, uniformly for
$t\in[x^{-1},2x^{-1}]$ and all sufficiently small $x$,
\begin{equation}
  B_\nu(t)\le CxF(x).
  \label{eq:B-shell-upper}
\end{equation}
If $r,s$ are in the stated shells, then $rs\ge c_1x^2$ and
$r+s\le c_2x$.  Restricting \eqref{eq:Rnu} to
$t\in[x^{-1},2x^{-1}]$ therefore gives
\[
 R_\nu(r,s)
 \ge c x^2\int_{x^{-1}}^{2x^{-1}}
       \frac{\dd t}{xF(x)}
 \ge\frac{c'}{F(x)}
 \ge\frac{c''}{w_k}.
\]
\end{proof}

We also need a weighted Poincar\'e inequality for an eventually geometric
sequence of shell masses.

\begin{lemma}[Geometric weighted Poincar\'e inequality]
\label{lem:geometric-poincare}
Let $(w_k)_{k\ge K}$ be positive and suppose that
$w_{k+1}/w_k\le\rho<1$ for all $k\ge K$.  For a sequence $(m_k)$,
\begin{equation}
 \sum_{k\ge K}w_k(m_k-m_K)^2
 \le C_\rho\sum_{k>K}w_k(m_k-m_{k-1})^2.
 \label{eq:geometric-poincare}
\end{equation}
Consequently the same right-hand side controls the weighted variance of
$(m_k)_{k\ge K}$.
\end{lemma}

\begin{proof}
Put $d_j=m_j-m_{j-1}$ and $a_j=\sqrt{w_j}d_j$.  For $j\le k$,
$w_k/w_j\le\rho^{k-j}$, and hence
\[
 \sqrt{w_k}(m_k-m_K)
 =\sum_{j=K+1}^k\sqrt{\frac{w_k}{w_j}}a_j.
\]
Young's convolution inequality on $\ell^2$, with the summable kernel
$(\rho^{r/2})_{r\ge0}$, proves \eqref{eq:geometric-poincare}.  Weighted
variance is no larger than squared distance from the fixed value $m_K$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rv-gap}]
Choose $K$ so that Lemma~\ref{lem:rv-kernel-lower} holds and
$w_{k+1}/w_k\le\rho<1$ for $k\ge K$.  Put
$I_\circ=(2^{-K},1]$ and $w_\circ=\nu(I_\circ)$.  For $K$ large,
$w_\circ>0$ and $w_K>0$.  Restricting \eqref{eq:Rnu} to $t\in[0,1]$, and
using $B_\nu(t)\le1$, gives a positive lower bound for $R_\nu$ on
$[2^{-K-1},1]^2$.  In particular, the Dirichlet form controls both the variance
inside the core and the squared difference between the core mean and the mean
on $I_K$.

Because $Q$ is a symmetric Markov operator with kernel $R_\nu$ relative to
$\nu$, its Dirichlet form is
\begin{equation}
 \langle f,(I-Q)f\rangle
 =\frac12\iint (f(r)-f(s))^2R_\nu(r,s)\,\nu(\dd r)\nu(\dd s).
 \label{eq:rv-dirichlet-form}
\end{equation}
Let $m_\circ$ be the $\nu$-average of $f$ on $I_\circ$ and let $m_k$ be its
average on $I_k$.  The same-shell part of
\eqref{eq:rv-shell-lower} yields
\begin{equation}
 \langle f,(I-Q)f\rangle
 \ge c\left\{\int_{I_\circ}|f-m_\circ|^2\dd\nu
       +\sum_{k\ge K}\int_{I_k}|f-m_k|^2\dd\nu\right\},
 \label{eq:rv-within-shell}
\end{equation}
while the core--first-shell and adjacent-shell parts, followed by Jensen's
inequality, give
\begin{equation}
 \langle f,(I-Q)f\rangle
 \ge c\left\{w_K(m_K-m_\circ)^2
       +\sum_{k>K}w_k(m_k-m_{k-1})^2\right\}.
 \label{eq:rv-between-shell}
\end{equation}
Since $\sum_{k\ge K}w_k\le w_K/(1-\rho)$,
Lemma~\ref{lem:geometric-poincare} gives
\begin{align}
 \sum_{k\ge K}w_k(m_k-m_\circ)^2
 &\le 2C_\rho\sum_{k>K}w_k(m_k-m_{k-1})^2
       +\frac{2w_K}{1-\rho}(m_K-m_\circ)^2.
 \label{eq:core-shell-poincare}
\end{align}
Combining this with \eqref{eq:rv-within-shell}--\eqref{eq:rv-between-shell}
and $\Var_\nu(f)\le\int|f-m_\circ|^2\dd\nu$ yields
\begin{equation}
  \Var_\nu(f)
  \le C_\nu\langle f,(I-Q)f\rangle.
  \label{eq:rv-poincare}
\end{equation}
Since $Q=CC^*$ is positive semidefinite, \eqref{eq:rv-poincare} implies
$\norm{Q}_{L^2_0(\nu)}\le1-c_\nu$ for some $c_\nu>0$.  Therefore
\[
  q(\nu)=\norm{C}_{L^2_0(\mu_\nu)\to L^2_0(\nu)}
  \le\sqrt{1-c_\nu}<1.
\]
The power-law law \eqref{eq:power-law-law} has $F(x)=x^\alpha$, so it is a
special case.
\end{proof}

\begin{remark}
The proof gives no sharp value of $q(\nu)$.  Even for the exact power-law law,
determining the optimal gap appears to be a nontrivial Mellin-analytic problem.
\end{remark}

\section{Applications}
\label{sec:applications}

\subsection{Comparable arrays}

\begin{corollary}[Comparable rates]
\label{cor:comparable}
Suppose that after common rescaling all rates lie in $[c,1]$ for some fixed
$c>0$.  Then the conclusions of Theorem~\ref{thm:main-spectral} hold.
\end{corollary}

\begin{proof}
For every $r\in[c,1]$,
\[
 r e^{-rt}\dd t\ge c e^{-t}\dd t.
\]
Thus all conditional time laws contain the common probability component
$e^{-t}\dd t$ with mass $c$.  The common-component decomposition and
Jensen's inequality give $q(\nu)\le\sqrt{1-c}<1$ for every subsequential
empirical rate law $\nu$.  Although the full sequence of empirical laws need
not converge, every subsequence has a further convergent subsequence, and
Theorem~\ref{thm:main-spectral} gives the same universal limit on each such
refinement.  The subsequence principle proves the full conclusion.
\end{proof}

\subsection{Power-law and Sukhatme spectra}

\begin{proof}[Proof of Corollary~\ref{cor:power-law-spectra}]
Normalize by $n^\gamma$.  The empirical measure of
$(j/n)^\gamma$, $1\le j\le n$, converges to the pushforward of Lebesgue measure
under $x\mapsto x^\gamma$.  Its density is
\[
 \frac1\gamma r^{1/\gamma-1}\dd r=\nu_{1/\gamma}(\dd r).
\]
The assignment of this multiset to labels does not change the empirical rate
law.  Apply Theorems~\ref{thm:main-spectral} and
\ref{thm:rv-gap}.  The Sukhatme case is $\gamma=1$.
\end{proof}

The ordered Sukhatme profile $n,n-1,\ldots,1$ also has a distinct microscopic
terminal theory: its fixed points have logarithmic intensity and a terminal
Poisson process; see \cite{LongSukhatme2026} and the historical exponential
spacing representations of Sukhatme~\cite{Sukhatme1937} and
R\'enyi~\cite{Renyi1953}.  The present macroscopic result is insensitive to
ordering and therefore belongs to a different universality mechanism.

\subsection{Regularly varying spectra}

\begin{lemma}[Empirical law of a regularly varying spectrum]
\label{lem:rv-empirical}
Let $a_m=m^\gamma L(m)$ be positive and regularly varying with index
$\gamma>0$, and put $M_n=\max_{1\le j\le n}a_j$.  Then
\[
 \frac{M_n}{a_n}\longrightarrow1
\]
and
\begin{equation}
 \frac1n\sum_{j=1}^n\delta_{a_j/M_n}
 \Rightarrow\nu_{1/\gamma}.
 \label{eq:rv-empirical}
\end{equation}
\end{lemma}

\begin{proof}
For every fixed $\delta\in(0,1)$, the uniform convergence theorem for regular
variation gives
\[
 \sup_{x\in[\delta,1]}
 \left|\frac{a_{\lfloor nx\rfloor}}{a_n}-x^\gamma\right|\to0.
\]
Potter bounds imply that for any $\epsilon\in(0,\gamma)$ there is $C_\epsilon$
such that, apart from finitely many indices,
\[
 \frac{a_j}{a_n}\le C_\epsilon(j/n)^{\gamma-\epsilon},
 \qquad j\le n.
\]
Since $M_n\ge a_n$, it remains to prove the matching upper bound.  On
$[\delta n,n]$ this follows from uniform convergence, while Potter bounds make
$\sup_{j\le\delta n}a_j/a_n$ arbitrarily small after first choosing $\delta$
and then $n$ large; the finitely many exceptional initial indices are
$o(a_n)$.  Hence $M_n/a_n\to1$.  For every bounded continuous $\varphi$, split
the Riemann sum at $\delta n$.  The small-index part has mass at most $\delta$, while on
$[\delta,1]$ uniform convergence gives
\[
 \frac1n\sum_{j=1}^n\varphi(a_j/M_n)
 \longrightarrow\int_0^1\varphi(x^\gamma)\dd x.
\]
The latter is integration against $\nu_{1/\gamma}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:regularly-varying}]
The empirical normalized rate law is independent of the assignment to labels.
Lemma~\ref{lem:rv-empirical} identifies its limit as
$\nu_{1/\gamma}$, and Theorems~\ref{thm:main-spectral} and
\ref{thm:rv-gap} apply.
\end{proof}

For the exact power-law spectrum, the late-clock mass has the explicit decay
\begin{equation}
 \overline\nu(U)
 =\alpha\int_0^1r^{\alpha-1}e^{-rU}\dd r
 \asymp U^{-\alpha}.
 \label{eq:power-tail}
\end{equation}
Thus the uncontrolled-row term in orbit balance is
$O(U^{-\alpha/2})=O(U^{-1/(2\gamma)})$.  This is qualitative here because the
mesh and cutoffs are fixed before $n\to\infty$, but it identifies the correct
endpoint leakage scale.

\section{Spectral boundary and further questions}
\label{sec:boundary}

The following theorems distinguish rate laws with a linear orbit-balance
estimate from laws with channel norm one. Theorem~\ref{thm:main-spectral}
applies in both cases.

\begin{theorem}[Dyadic-doubling criterion]
\label{thm:dyadic-doubling}
Let $\nu$ be a probability law on $(0,1]$, and put
\[
 w_k=\nu((2^{-k-1},2^{-k}]).
\]
Suppose that, for some constants $0<a\le b<1$ and every sufficiently large
$k$, one has $w_k>0$ and
\[
 a\le\frac{w_{k+1}}{w_k}\le b.
\]
Then $q(\nu)<1$.
\end{theorem}

\begin{proof}
Choose $K$ so that the ratio bounds hold for $k\ge K$, and let
$I_k=(2^{-k-1},2^{-k}]$.  Put $x=2^{-k}$ and
$t\in[x^{-1},2x^{-1}]$.  The contribution of the inner shells to
$B_\nu(t)$ is at most
\[
 \sum_{m\ge0}2^{-k-m}w_{k+m}
 \le xw_k\sum_{m\ge0}(b/2)^m.
\]
For an outer shell $I_{k-m}$ with $1\le m\le k-K$, one has
$r\le2^mx$, $rt\ge2^{m-1}$, and $w_{k-m}\le a^{-m}w_k$.  Its
contribution is at most
\[
 xw_k(2/a)^m e^{-2^{m-1}}.
\]
The sum over $m\ge1$ converges.  The remaining core $(2^{-K},1]$ contributes
at most $e^{-2^{-K}/x}=o(xw_k)$, since $w_k\ge w_Ka^{k-K}$.  Thus, uniformly
on the stated time interval and for all sufficiently large $k$,
\begin{equation}
 B_\nu(t)\le Cxw_k.
 \label{eq:dyadic-density-upper}
\end{equation}

If $r,s$ lie in $I_k$, or in the adjacent shells $I_k,I_{k-1}$, then
$rs\ge c_1x^2$ and $r+s\le c_2x$.  Restricting \eqref{eq:Rnu} to
$[x^{-1},2x^{-1}]$ and using \eqref{eq:dyadic-density-upper} gives
\[
 R_\nu(r,s)\ge c/w_k.
\]
After enlarging $K$ if necessary, the core has positive mass.  Restricting
\eqref{eq:Rnu} to $t\in[0,1]$ gives a positive kernel lower bound joining
the core to $I_K$ and within the core.  The within-shell and adjacent-shell
estimates in \eqref{eq:rv-within-shell}--\eqref{eq:rv-between-shell} therefore
hold in this setting.  Lemma~\ref{lem:geometric-poincare} and
\eqref{eq:core-shell-poincare}, with $\rho=b$, give
\[
 \Var_\nu(f)\le C_\nu\langle f,(I-C_\nu C_\nu^*)f\rangle.
\]
Positivity of $C_\nu C_\nu^*$ now yields $q(\nu)<1$.
\end{proof}

The criterion permits oscillating shell ratios and atomic or singular rate
laws.  It also implies Theorem~\ref{thm:rv-gap}, because a regularly varying
lower tail of index $\alpha>0$ has $w_{k+1}/w_k\to2^{-\alpha}\in(0,1)$.

\begin{theorem}[Slowly varying boundary]
\label{thm:slow-boundary}
Let $\nu$ be a probability law on $(0,1]$.  Suppose
$F_\nu(x)=\nu((0,x])$ is positive for all sufficiently small $x$, tends to
zero, and is slowly varying at zero.
Then $q(\nu)=1$.
\end{theorem}

\begin{proof}
In the joint exponential channel, define
\[
 A_\delta=\{R\le\delta\},\qquad
 B_\delta=\{T>1/\delta\},\qquad
 a_\delta=F_\nu(\delta).
\]
The Laplace--Stieltjes Abelian theorem at index zero
\cite[Chapter~1]{BGT1987} gives
\[
 \Pp(B_\delta)=\int e^{-r/\delta}\nu(\dd r)\sim a_\delta.
\]
Also, $1-e^{-z}\le z$ and Stieltjes integration by parts yield
\begin{align*}
 \Pp(A_\delta\setminus B_\delta)
 &\le\delta^{-1}\int_{(0,\delta]}r\nu(\dd r)\\
 &=F_\nu(\delta)-\delta^{-1}\int_0^\delta F_\nu(u)\dd u
 =o(a_\delta).
\end{align*}
For the last equality, substitute $u=\delta v$ and apply dominated
convergence to $F_\nu(\delta v)/F_\nu(\delta)$ on $0<v<1$: slow variation
gives pointwise convergence to one, and monotonicity bounds the ratio by one.
Consequently $\Pp(A_\delta\cap B_\delta)\sim a_\delta$, while both marginal
probabilities are asymptotic to $a_\delta\to0$.  Hence
\[
 \Corr(\one_{A_\delta},\one_{B_\delta})\longrightarrow1.
\]
The channel norm $q(\nu)$ dominates each of these correlations and is at most
one, proving the claim.
\end{proof}

\begin{corollary}[Answer to Question 9.3 of the first version]
\label{q:sharpness}
For every limiting rate law with $\nu(\{0\})=0$, including those with
$q(\nu)=1$, every deterministic arrangement satisfies
\eqref{eq:gem-main}--\eqref{eq:uniform-root-main}.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:main-spectral}. The norm-one case occurs, for
example, for the law with distribution function
$F(r)=1/(1+\log(1/r))$ on $(0,1]$, by Theorem~\ref{thm:slow-boundary}.
Its quantiles $F^{-1}(i/n)$ give normalized arrays with this limiting law.
This answers both questions in \cite[Question~9.3]{LongSpectralV1} in the negative.
\end{proof}

\paragraph{Sharpness for arbitrary arrangements.}
Take $n=2m$, with rate one on labels $1,\ldots,m$ and rate $n^{-10}$ on
labels $m+1,\ldots,n$. The limiting rate law is
$(\delta_1+\delta_0)/2$. The probability that some fast clock exceeds $n$
or some slow clock is at most $n$ is at most
$m e^{-n}+m(1-e^{-n^{-9}})=o(1)$. Off this event the two label intervals
are also the two rank intervals. The within-block orders are independent
uniform permutations and independent of the ordered clock values in the two
blocks, by exchangeability and independence. Thus the ranked limit in
$\ell^1$ is the decreasing rearrangement of
$(P_1/2,P_2/2,\ldots,Q_1/2,Q_2/2,\ldots)$, where $P,Q$ are independent
$\PD(1)$ partitions (use interleaving of the two sequences and continuity
of sorting). Its largest part is at most $1/2$, whereas the first
size-biased $\GEM(1)$ stick alone exceeds $1/2$ with probability $1/2$.

For the same rate multiset, put the fast labels in the second half instead.
On the same separation event the permutation exchanges the two halves by
independent uniform bijections. Its square restricted to the first half is
a uniform permutation of $m$ labels: conditional on either bijection, their
composition is uniform. Each of its $k$-cycles lifts to one $2k$-cycle of
the original permutation. Consequently the ranked lengths divided by $2m$
have the single $\PD(1)$ limit in this arrangement. Together the two
arrangements show exactly how an atom at zero can destroy a conclusion
based solely on the empirical rate law.

A useful continuum-of-scales test family is explicit.  For $\beta>0$, let
\begin{equation}
 \nu_\beta(\dd r)=\frac{1}{\beta r}
 \one_{[e^{-\beta},1]}(r)\dd r.
 \label{eq:log-uniform-law}
\end{equation}
This is the limiting normalized rate law of
$\theta_{n,i}=\exp(\beta i/n)$.

\begin{proposition}[Degeneration of the log-uniform channel]
\label{prop:log-uniform-lower}
For every $\beta>0$,
\begin{equation}
 q(\nu_\beta)\ge
 \frac{\beta}{\sqrt{\beta^2+2\pi^2}}
 =1-\frac{\pi^2}{\beta^2}+O(\beta^{-4}).
 \label{eq:log-uniform-gap-lower}
\end{equation}
\end{proposition}

\begin{proof}
Write $R=e^{-X}$ with $X\sim\Unif(0,\beta)$.  If $E\sim\Exp(1)$ is
independent, then $T=E/R=Ee^X$, so
$\log T=X+\log E$.  Maximal correlation dominates the ordinary correlation of
the centered functions $X=X(R)$ and $\log T$.  Since
$\Var X=\beta^2/12$ and $\Var(\log E)=\pi^2/6$,
\[
 q(\nu_\beta)\ge\Corr(X,\log T)
 =\sqrt{\frac{\Var X}{\Var X+\Var(\log E)}}
 =\frac{\beta}{\sqrt{\beta^2+2\pi^2}}.
\]
\end{proof}

Since $\nu_\beta$ is supported on $[e^{-\beta},1]$, the comparable-support
bound gives $q(\nu_\beta)<1$.  Thus, for every $\beta>0$, the norm gap satisfies
\[
 0<1-q(\nu_\beta)
 \le1-\frac{\beta}{\sqrt{\beta^2+2\pi^2}}
 \le\frac{\pi^2}{\beta^2}.
\]
The last inequality follows from $(1+x)^{-1/2}\ge1-x/2$ for $x\ge0$.

\begin{question}[Growing log-linear spectra]
\label{q:log-linear-growth}
For
\[
 \theta_{n,i}=\exp(\beta_n i/n),
 \qquad \beta_n\longrightarrow\infty,
\]
determine the largest-cycle scale and the maximal growth regime of $\beta_n$
for which the $\PD(1)$ limit persists.  Is there a sharp transition between
macroscopic and submacroscopic cycles?
\end{question}

After normalization the empirical spectrum collapses to an atom at zero, so
this problem is outside Theorem~\ref{thm:main-spectral}.  Unlike a finite
hierarchy of separated scales, it has a continuum of logarithmic rate scales.
Corollary~\ref{cor:colour-applications} gives a positive range through
$\limsup\beta_n/\log n\le1/2$ for every placement. The maximal range and the
behaviour beyond this sufficient condition are open.

\begin{conjecture}[Multiscale endpoint phase]
\label{conj:multiscale}
Suppose that, after normalization by the largest rate scale, the empirical rate
law has a positive atom at zero, and that the vanishing-rate sector admits one
or more nontrivial limits after successive rescalings.  Then the cycle
partition has a hierarchical multiscale limit assembled from the
Poisson--Dirichlet partitions of the successive rate scales, with a
continuum-scale analogue when the logarithmic spectrum does not separate into
finitely many levels.
\end{conjecture}

An atom at zero is excluded from Theorem~\ref{thm:main-spectral} because a
positive fraction of clocks escapes every fixed time cutoff.  The two arrangements after Corollary~\ref{q:sharpness} show that any
multiscale description must retain how each sector is placed among the
rank intervals.

\begin{question}[Quantitative convergence]
\label{q:quantitative}
Under a uniform spectral gap and a polynomial bound
$\overline\nu(U)\le CU^{-\alpha}$, can one obtain an explicit rate of
convergence to $\GEM(1)$ or $\PD(1)$ in Wasserstein or bounded-Lipschitz
metric?
\end{question}

Section~\ref{sec:marking-rates} answers the finite-array version:
a uniform polynomial empirical tail suffices, and a uniform gap for the
empirical channels gives such a tail under the hypotheses of
Theorem~\ref{thm:main-spectral}. A gap and a tail bound for the limiting
channel alone allow arbitrarily slow convergence.

\begin{question}[Exact power-law gap]
\label{q:exact-gap}
Determine the exact value, or sharp asymptotics as $\alpha\downarrow0$ and
$\alpha\to\infty$, of $q(\nu_\alpha)$.  Is there a Mellin transform that
diagonalizes an appropriate scale-invariant comparison channel?
\end{question}

\section{Finite-size bounds from the two-colour construction}
\label{sec:marking-rates}

Write $W_1$ for Wasserstein distance with cost $\|x-y\|_1$ and let
$L^\downarrow_n$ be the ranked normalized cycle lengths.
For any band $0<a\le b$, let $m$ count the rates in $[a,b]$ and put
$d=1-m/n$, $u=a/b$. The band may depend on $n$ and need not contain
the largest rate.

\begin{theorem}[A finite bound uniform over rate arrangements]
\label{thm:colour-rate}
For all positive rate vectors,
\[
 W_1(\mathcal L(L^\downarrow_n),\PD(1))
 \le \min\!\left\{2,\ C\inf_{0<a\le b}
     \left(d+\frac{1+\log n}{n u^2}\right)\right\}
\]
with a universal $C$. If all rates lie in a band of fixed ratio $b/a$,
the distance is of order $(1+\log n)/n$. The same order holds in
physical size-biased order with target $\GEM(1)$ for this class.
\end{theorem}

The equal-rate case has the classical couplings of Arratia, Barbour and
Tavar\'e~\cite{ABT2006}. Here path weights are random and may be dependent
before the marked times are exposed.

\subsection{Two colours and the mass of the contracted paths}

Use label-to-rank arrows $i\mapsto\sigma(i)$ and write $T_i$ for the
clock of label $i$, of rate $\lambda_i$. Fix $0<a\le b$ and set
$I=\{i:a\le\lambda_i\le b\}$, $m=|I|$, $u=a/b$, and $d=1-m/n$.
Give unit mass to each vertex in $G=\sigma(I)$ and zero mass elsewhere.
On each cycle its mass equals the number of its labels in $I$, since
$\sigma$ permutes the vertices of that cycle. Attaching mass to targets
will ensure that every contracted path has positive mass.

Independently conditional on the clocks, colour the arrow out of each
$i\in I$ red or blue, with probability
$\tfrac12 e^{-(b-\lambda_i)T_i}$ for each colour, and otherwise leave
it uncoloured. Arrows out of $I^{\rm c}$ are uncoloured. Regard an
arrow's colour as attached to its target. Write $M$ for the number
of coloured arrows and $N$ for the number of red arrows.
Delete just the red arrows. The remaining graph consists of cycles
and $N$ directed paths, including one-vertex paths.
Write $H$ for the total $G$-mass of the remaining cycles, $w_j$ for
the $G$-mass of the $j$th path, and $S_2=\sum_{j=1}^N w_j^2$.

\begin{lemma}[Colour bounds for active mass]\label{lem:colour-moments}
Each $w_j\ge1$ and $H+\sum_j w_j=m$. Conditional on the red source
set, the clocks outside it and the ordered unlabelled clocks inside
it, $H$ and the path masses are determined and the red arrows close the
paths by a uniform permutation. Moreover
\[
 \mathbb E M=\sum_{i\in I}\lambda_i/b,\qquad
 \mathbb E N=\tfrac12\mathbb E M,\qquad
 \mathbb E H\le 2/u,\qquad
 \mathbb E S_2\le m+4\mathbb E M/u^2 .
\]
In particular $\mathbb P(N<\mathbb E M/4)\le e^{-\mathbb E M/16}$.
The statements include empty path lists and empty bands.
\end{lemma}

\begin{proof}
The joint density of $T_i=t$ and a specified colour is
$(\lambda_i/2)e^{-bt}$. The marks are independent between sources.
Conditional on the red source set, all red times are independent of
the remaining clocks and have the common $\mathrm{Exp}(b)$ law.
After revealing their ordered times the red target set is fixed and
its matching to the red sources is uniform. All arrows from nonred
sources are fixed, so $G$ is the union of the red targets and the known
targets of the nonred sources in $I$. Every path starts at a red
target, giving $w_j\ge1$. Matching its last vertex to the initial
vertex of another path closes the paths by a uniform permutation.
This proves the structural statements. The mark means give the
first two identities, and the usual lower-tail Chernoff bound for
the red count gives the probability estimate.

We will also expose the uncoloured-source clocks, the union of the
marked sources and the ordered unlabelled times of their union.
Conditional on these data, matching the marked targets to the marked
sources induces a uniform permutation of the $M$ marked targets:
follow each target through unmarked arrows and then its next marked
arrow. The colours on these targets are independent fair coins,
independent of this permutation. Indeed, the mark density of the union
is $\lambda_i e^{-bt}$ and a marked source receives an independent
fair coin. These coins remain independent after the uniform matching.
Write $s_v$ for the ordered clock time at target rank $v$, and
$B_v=\exp((b-a)s_v)$. Conditional only on the marked source set,
the unordered collection of the marked-target times is an independent
$\mathrm{Exp}(b)$ sample. In particular, for $M\ge1$ the mean of
$M^{-1}\sum_{v\ {\rm marked}}B_v$ is $1/u$, and for $M\ge2$ the mean
of the ordered distinct-pair average of $B_v B_w$ is $1/u^2$.
Here and below these mean identities also hold conditional on $M$.

First condition on all clocks, fixing $G$ and $\sigma$. If $v\in G$,
its incoming arrow has blue probability at least $1/(2B_v)$.
Conditioning on its cycle avoiding red can only increase this
probability, by independence of different arrows. Consequently
\[
 \mathbb E H\le 2\,\mathbb E\!
 \sum_{v\ {\rm marked}} B_v\,
  {\bf1}\{v\text{ belongs to an all-blue marked cycle}\}.
\]
A specified one of $M\ge1$ marked targets has uniform cycle
cardinality on $\{1,\ldots,M\}$. The conditional probability in the
last display is $M^{-1}\sum_{k=1}^M2^{-k}\le 1/M$ under the union
exposure. Taking the time average proves $\mathbb E H\le2/u$.
The sum on the right is zero on $M=0$; the comparison preceding it
was made before knowing $M$.

For distinct vertices $v,w$ on the same cycle let $(v,w]$ denote
the portion strictly after $v$ up to and including $w$, following
the direction of $\sigma$. If two vertices lie on the same red-cut
path, one of their two directed portions has no red target. The
diagonal contribution to $S_2$ is at most $m$. Thus its off-diagonal
part is at most twice the number of ordered $v,w\in G$ on the same
cycle with $(v,w]$ free of red. Given the clocks, conditioning on
the latter event leaves the incoming colour at $v$ unrestricted
and conditions the incoming colour at $w$ only to be nonred.
Independence shows that both endpoints can be required blue at a
cost of at most $4B_v B_w$. Once both are blue their sources are
automatically eligible. In the projection onto marked targets, the
ordered arc from $v$ to $w$, now including both endpoints, must be
entirely blue.

For distinct specified marked targets and $M\ge2$, the probability
that $w$ occurs $k$ steps ahead of $v$ before the orbit closes is
at most $1/(M-1)$ for each $1\le k<M$: conditional on reaching a
$k$th distinct successor, its label is uniform among the $M-1$
other targets. The probability that the resulting $k+1$ targets
are blue is $2^{-(k+1)}$. The all-blue arc probability is therefore
at most $1/[2(M-1)]$. On averaging over ordered pairs, the preceding
comparisons give
\[
 \mathbb E(S_2-m)\le
 4\,\mathbb E\!\left[
 {\bf1}_{\{M\ge2\}}\frac{1}{M-1}
 \sum_{v\ne w\ {\rm marked}} B_vB_w\right]
 \le 4\mathbb E M/u^2 .
\]
For $M\le1$ the distinct-pair witness sum is empty; no division by
$M-1$ is needed. This proves the claim.
\end{proof}

\subsection{Rounding a mass-uniform cut to a prefix}

\begin{lemma}[Weighted-prefix coupling]\label{lem:prefix-rounding}
Assign positive integer weights $w_1,\ldots,w_N$ to the elements of a
uniform permutation, where $N\ge1$. Write $W=\sum_i w_i$ and $H_N=\sum_{j=1}^N 1/j$.
Order the cycles by successively picking a remaining element
proportionally to its weight and deleting its entire cycle.
Let $X$ be their sequence of weights divided by $W$, padded with zeros.
There is a coupling to $G\sim\mathrm{GEM}(1)$ such that
\[
 \mathbb E\|X-G\|_1\le H_N\,\frac{\sum_i w_i^2}{NW}.
\]
Decreasing rearrangement gives the same
upper bound for coupling the ranked masses to $\mathrm{PD}(1)$.
\end{lemma}

\begin{proof}
For a nonempty subset $B$ of size $k$, write $w(B)=\sum_{i\in B}w_i$.
The chance that $B$ forms one cycle is
$(k-1)!(N-k)!/N!=1/[k\binom Nk]$.
The chance that the next weight-proportional pick lies in $B$ is
$w(B)/W$. Given that $B$ is the selected cycle, the remaining
permutation is uniform on its complement.

Draw a fresh uniform ordering of the $N$ elements and an independent
$U$ uniform on $(0,1)$. Take the shortest prefix whose weight is at
least $UW$. For each $B$ of size $k$, the first $k$ elements form
$B$ with probability $1/\binom Nk$. Conditional on this event, the
last element of the prefix of length $k$ is uniform in $B$. Its
weight gives the length of the interval of cut locations selecting
exactly this prefix. Thus the chance of selecting $B$ is
$w(B)/[Wk\binom Nk]$, as required. Redraw the ordering of the
remaining set at each step. These auxiliary orderings sample the
cycle sets and need not give the cyclic order within any cycle.

Write $D=w(B)-UW$ for the overshoot when the current residual weight is
$W$. Conditional on the selected set $B$, its last label is $i\in B$
with probability $w_i/w(B)$: before locating the cut this last label
was uniform in $B$, and its interval of accepting cut locations has
length $w_i$. Given $B$ and its last label $i$, the cut is uniform
on that interval, so the expected overshoot is $w_i/2$.
Consequently the expected overshoot, conditional on the past and the
selected cycle set $B$, is $\sum_{i\in B}w_i^2/(2w(B))$.
Summing over the successive cycles removes their order. If $C(i)$ is
the cycle of $i$ in the uniform permutation, then
\[
 \mathbb E\sum_j D_j
   =\frac12\mathbb E\sum_{i=1}^N\frac{w_i^2}{w(C(i))}
   \le\frac12\sum_{i=1}^N w_i^2\,
                 \mathbb E\frac1{|C(i)|}
   =\frac{H_N}{2N}\sum_{i=1}^N w_i^2 .
\]
The inequality uses $w_i\ge1$. For the last equality, the cycle of
any prescribed label has cardinality uniform on $\{1,\ldots,N\}$:
summing its subset probabilities over the $\binom{N-1}{k-1}$
sets of size $k$ containing that label gives $1/N$.

Use the same independent cuts $U_j$ for the ideal stick-breaking
process, starting both sticks at $W$. Let $\Delta_j$ be the ideal
remaining mass minus the actual remaining mass after step $j$.
Continue the uniform cuts after exhaustion with actual mass and
overshoot zero. Then $\Delta_0=0$ and
$\Delta_j=(1-U_j)\Delta_{j-1}+D_j\ge0$. The actual minus the ideal
mass of piece $j$ is $D_j-U_j\Delta_{j-1}$.
Since $\Delta_j\to0$ almost surely, the recursion gives
$\sum_j U_j\Delta_{j-1}=\sum_j D_j$. Thus the sum of all absolute
piece errors is at most $2\sum_j D_j$. Dividing by $W$ proves the
assertion. Decreasing rearrangement is a contraction in $\ell^1$.
\end{proof}

\begin{lemma}[Transfer to physical size-biased order]\label{lem:transfer-order}
Suppose a random ranked mass partition $P$ of total mass one is
coupled to $Q\sim\mathrm{PD}(1)$ with
$\varepsilon=\mathbb E\|P-Q\|_1$. There is a coupling of its
size-biased order $\widetilde P$ to $\widetilde Q\sim\mathrm{GEM}(1)$
such that, for every integer $k\ge0$,
\[
 \mathbb E\|\widetilde P-\widetilde Q\|_1
 \le (2k+2)\varepsilon+2^{1-k}.
\]
In particular the bound is $O(\varepsilon\log(1/\varepsilon))$
as $\varepsilon\downarrow0$.
\end{lemma}

\begin{proof}
Index the two sequences by their common ranked coordinates, including
zeros. While the selections agree, let $I$ be the remaining index set
and let $x=P(I)$, $y=Q(I)$, $d=\sum_{i\in I}|P_i-Q_i|$.
When $x,y>0$, maximally couple the next indices drawn from
$P_i/x$ and $Q_i/y$ on $I$. Their total variation distance is
at most $d/\max(x,y)$. For example, if $x\ge y$, use the triangle
inequality with common denominator $x$ and $|x-y|\le d$.
Following a first mismatch any coupling of subsequent draws preserving
the two marginal laws suffices, and the entire cost from this step
onwards is bounded by $x+y$. Its conditional expectation restricted
to a first mismatch at this step is at most $2d$. If one residual
mass is zero, stop matching and charge its counterpart's whole
mass $d$ at that step.

Write $\delta=\|P-Q\|_1$. Matched coordinates before any mismatch
cost at most $\delta$ in total. The expected cost of a first mismatch
within $k$ draws is at most $2k\varepsilon$, since $d\le\delta$.
After $k$ matches the whole tail costs at most $2y+\delta$.
The marginal size-biased order of $Q$ has independent uniform
stick fractions, so the unconditional expected residual $Q$-mass
after its first $k$ selections is $2^{-k}$. Restricting this
nonnegative mass to the matching event can only reduce its
expectation. Adding the three estimates proves the bound.
\end{proof}

\subsection{Proof of the finite bound and its consequences}

\begin{proof}[Proof of Theorem~\ref{thm:colour-rate}]
Fix a band. We can assume $m\ge n/2$, since the cost is at most two.
Use Lemma~\ref{lem:colour-moments}, and put $\mu=\Ee N=\Ee M/2$.
The red count is a sum of independent Bernoulli variables, so
$\mu\ge m u/2$ and $\Pp(N<\mu/2)\le e^{-\mu/8}$.
On $N\ge\mu/2$ the positive active weights total $W=m-H$.
Apply Lemma~\ref{lem:prefix-rounding} conditional on the red reveal.
Scale its coupling by $W/n$. Restoring the inactive targets and the
active vertices of red-free cycles adds $(n-W)/n$ in mass, and rescaling
the comparison partition to total mass one costs the same amount.
Sorting contracts $\ell^1$. Hence
\[
 W_1(\mathcal L(L^\downarrow_n),\PD(1))
 \le 2e^{-\mu/8}+2d+\frac{2\Ee H}{n}
       +\frac{2(1+\log n)}{n\mu}\Ee S_2 .
\]
Here the bad event can be coupled to an independent $\PD(1)$ sample.
Use $\Ee H\le 2/u$, $\Ee S_2\le m+C\mu/u^2$,
$m/\mu\le2/u$ and $\mu\ge nu/4$ to obtain the asserted upper bound.

For the size-biased assertion take all rows in the band of Lemma~\ref{lem:colour-moments}, and put
$R=b/a$. Condition on its red reveal. The $N$ paths have total physical
mass $W=n-H$ and $S_2=\sum_jw_j^2$. On $N>0$, use
Lemma~\ref{lem:prefix-rounding} to couple the masses of the cycles
meeting red, in their own size-biased order and now divided by $n$,
to $(W/n)G$, $G\sim\mathrm{GEM}(1)$. The conditional expected
$\ell^1$ error is at most $H_N S_2/(Nn)$.

To insert the red-free cycles, condition on the realized masses
of the red cycles and their size-biased ordering. Before the first
insertion, when their remaining total mass is $x>0$, select the next
cycle from the red-free collection with probability $H/(x+H)$,
using a fresh coin. Otherwise follow the given red ordering.
Within the red-free collection choose proportionally to mass.
Continue interleaving with the same proportional rule, using its
remaining mass in place of $H$. This preserves the physical
size-biased law. A first insertion at residual mass $x$ costs at
most $(2x+H)/n$ in the entire tails of the interleaved and red-only
sequences. Multiplied by the conditional insertion probability,
this is at most $2H/n$ per potential red draw. If all $K$ red cycles
come first, their tails differ by $H/n$. Thus the conditional
expected insertion cost is at most $(2K+1)H/n$.
Given the red reveal, $H$ is fixed and $K$ is the cycle count of a
uniform permutation on $N$ paths, of mean $H_N$.
The rescaling from $(W/n)G$ to $G$ itself costs $H/n$.
Together these bounds give
\[
 \frac{H_NS_2}{Nn}+\frac{(2H_N+2)H}{n}\qquad(N>0).
\]
Lemma~\ref{lem:colour-moments} gives $\mathbb E S_2=O_R(n)$,
$\mathbb E H=O_R(1)$, and $\mathbb P(N<n/(4R))\le e^{-n/(16R)}$.
On this exceptional event, which includes $N=0$, use the trivial
bound $2$. The resulting upper bound is $O_R(H_n/n)$, also after
decreasing rearrangement.

For the lattice lower bound of Arratia, Barbour and Tavar\'e~\cite[Theorem~2.1]{ABT2006}, let
$P\sim\PD(1)$. A size-biased pick from $P$ is uniform on $(0,1)$,
so $\Ee\sum_j f(P_j)=\int_0^1 f(x)\dd x/x$ for $f\ge0$ with $f(0)=0$.
In every coupling, the cost of matching these coordinates to multiples of
$1/n$ is at least
\[
 \frac1n\Ee\sum_j\operatorname{dist}(nP_j,\mathbb Z)
  =\frac1n\int_0^n \operatorname{dist}(t,\mathbb Z)\frac{\dd t}{t}
  =\frac{\log n}{4n}+O(n^{-1}).
\]
Indeed the distance integrates to $1/4$ on each unit interval, and
replacing $1/t$ by $1/j$ on $[j,j+1]$ costs $O(j^{-2})$ for $j\ge1$.
The same bound holds in any ordering of the coordinates.
\end{proof}

\begin{corollary}[Finite polynomial tails and growing log-linear rates]
\label{cor:colour-applications}
For maximum-normalized rates let $F_n(x)=n^{-1}\#\{i:r_{n,i}\le x\}$.
If $F_n(x)\le A x^\alpha$ for $0<x\le1$ uniformly in $n$, put
$h_n=((1+\log n)/n)^{\alpha/(\alpha+2)}$. The ranked Wasserstein
error is $O_{A,\alpha}(h_n)$ and the size-biased error is
$O_{A,\alpha}(h_n(1+|\log h_n|))$.
For the spectrum $\{\exp(\beta_n i/n):1\le i\le n\}$, the ranked
and size-biased limits hold under every rearrangement whenever
$\limsup_{n\to\infty}\beta_n/\log n\le1/2$ and $\beta_n\ge0$.
\end{corollary}

\begin{proof}
Take $b=1$ and $a=((1+\log n)/n)^{1/(\alpha+2)}$ in
Theorem~\ref{thm:colour-rate} and apply Lemma~\ref{lem:transfer-order}.
The empirical clock tail $n^{-1}\sum_i e^{-Ur_{n,i}}\le A U^{-\alpha}$
for $U\ge1$ suffices since $F_n(x)\le e\,n^{-1}\sum_i e^{-r_{n,i}/x}$.
For the log-linear spectrum, discard the lowest $\lceil\eps n\rceil$
rates at any fixed $0<\eps<1$. The remaining band ratio is at most
$e^{(1-\eps)\beta_n}$. Its squared ratio times $(1+\log n)/n$
tends to zero. Send $\eps$ to zero and use the transfer lemma.
\end{proof}

More generally, suppose that after row-wise rescaling, for every
$\eps>0$ some fixed compact interval of $(0,\infty)$ eventually contains
at least $(1-\eps)n$ rates. The band bound gives ranked convergence by first
letting $n\to\infty$ and then $\eps\downarrow0$. Size-biased convergence
follows from Lemma~\ref{lem:transfer-order}. This permits exceptional
rates above the band as well as below it.

For a power spectrum $r_{n,i}=(i/n)^\gamma$ the ranked error is thus
$O_\gamma(((1+\log n)/n)^{1/(1+2\gamma)})$, including all
rearrangements of ordinary Sukhatme rates when $\gamma=1$.

\paragraph{Why the limiting spectrum alone does not determine a rate.}
Put rate $1$ on the first $n-k$ labels and rate $n^{-10}$ on the
last $k$, where $d_n=k/n\to0$. The limiting spectrum is $\delta_1$
with zero mean-zero channel norm and exponential clock tail.
With probability at least $1-n^{-8}$ every fast clock precedes every
slow clock, by the pairwise inversion bound. On that event the
permutation agrees with the direct sum of the independent within-block
uniform permutations. The expected squared-mass sum of that direct sum is
$((n-k)^2+k^2+n)/(2n^2)$, by the uniform tagged cycle length.
For $\PD(1)$ the mean is $1/2$. The squared-mass sum is $2$-Lipschitz
in $\ell^1$, so
\[
 W_1(\mathcal L(L^\downarrow_n),\PD(1))
 \ge \tfrac12\left(d_n(1-d_n)-1/(2n)-n^{-8}\right).
\]
The exceptional fraction can tend to zero arbitrarily slowly. This
explains the finite-array qualification in the quantitative question.

\subsection{A uniform gap for the empirical channels}

\begin{lemma}[Empirical gap and small rates]\label{lem:empirical-gap-tail}
Normalize the rates to $(0,1]$ and let $R_n$ have their empirical
law $\nu_n$. Suppose the medians of $X_n=-\log R_n$ are bounded
above and
\[
 \delta:=1-\sup_n q(\nu_n)^2>0 .
\]
For $s=\min\{1,\sqrt{2\delta/\zeta(2)}\}$ there is a constant $C$
depending only on the median bound and $\delta$ such that
\[
 \sup_n\mathbb E R_n^{-s}\le C,
 \qquad \nu_n((0,t])\le Ct^s\quad(0<t\le1).
\]
The median hypothesis holds if $\nu_n$ converges weakly to a law
with no atom at zero.
\end{lemma}

\begin{proof}
Suppress $n$ and take $Y=X+Z$ with $Z=\log E$,
$E\sim\mathrm{Exp}(1)$ independent of $X$.
Here $e^Y=E/R$ is the observed clock. The maximal correlation
$q(\nu_n)$ is invariant under bijective changes of both variables.
By the variance decomposition, for every square-integrable $f$
and every square-integrable estimator $g(Y)$,
\[
 \delta\,\mathrm{Var}(f(X))
 \le\mathbb E\,\mathrm{Var}(f(X)\mid Y)
 \le\mathbb E(f(X)-g(Y))^2 .
\]
Using $f(X)=X$, $g(Y)=Y-\mathbb EZ$ gives
$\mathrm{Var}(X)\le\mathrm{Var}(Z)/\delta=\zeta(2)/\delta$.
A median upper bound $K$ therefore yields
$\mathbb EX\le K+\sqrt{2\zeta(2)/\delta}$. Indeed, if
$\mathbb EX>K$, the event $X\le K$ already contributes at least
$(\mathbb EX-K)^2/2$ to the variance.

Write $M(t)=\mathbb E e^{tX}$, finite for each empirical law.
For $f=e^{tX/2}$ choose the best estimator of the form $c e^{tY/2}$.
Since $\mathbb E e^{tZ}=\Gamma(1+t)$, the minimum squared error is
$M(t)\eta(t)$ with
\[
 \eta(t)=1-\frac{\Gamma(1+t/2)^2}{\Gamma(1+t)} .
\]
Consequently $(1-\eta(t)/\delta)M(t)\le M(t/2)^2$.
For $x\ge1$ the classical series
$(\log\Gamma)''(x)=\sum_{k\ge0}(x+k)^{-2}\le\zeta(2)$
bounds the centered second difference of $\log\Gamma$ on $[1,1+t]$,
giving $0\le\eta(t)\le \zeta(2)t^2/4$. Thus for $0<t\le s$,
\[
 \log M(t)\le 2\log M(t/2)+\frac{\zeta(2)t^2}{2\delta}.
\]
Iteration and $2^j\log M(t/2^j)\to t\mathbb EX$ give
$\log M(t)\le t\mathbb EX+\zeta(2)t^2/\delta$. Taking $t=s$ and
using Markov's inequality proves the assertion. Finally, if the
stated weak limit has no zero atom, there is a continuity point
$r>0$ with $\nu([0,r])<1/2$. Eventually more than half the rates
are at least $r$, which bounds the medians; the finitely many
remaining rows also admit a common bound.
\end{proof}

\section{Positive cycle tilts and growing samples}
\label{sec:cycle-tilt}

Let $K_n$ be the total number of cycles and set
\[
 G_n(q)=\Ee q^{K_n},\qquad
 \frac{d\Pp_{n,q}}{d\Pp_n}=\frac{q^{K_n}}{G_n(q)},\qquad q>0.
\]
The same density tilts the augmented clock-and-mark probability space.
Auxiliary marks retain their conditional law given the clocks; the clocks
are no longer independent under $\Pp_{n,q}$. Write $\mathcal E_{q,r}$
for the Ewens sampling law on partitions of $[r]$: a specified partition
with blocks $D_1,\ldots,D_k$ has probability
\[
 \mathcal E_{q,r}(D_1,\ldots,D_k)
 =\frac{q^k}{(q)_r}\prod_{j=1}^k(|D_j|-1)!,\qquad
 (q)_r=q(q+1)\cdots(q+r-1).
\]
Here $\PD(0,q)$ uses the two-parameter notation; it is the one-parameter
law often denoted $\PD(q)$. Its physical size-biased order is
$\GEM(0,q)$, with independent $\mathrm{Beta}(1,q)$ stick factors
\cite[Chapter~3]{Pitman2006}.

\begin{lemma}[A sampled-partition transfer under any positive tilt]
\label{lem:tilted-sampling}
Suppose a reveal $\mathcal F$ leaves $C$ fixed closed cycles of total
physical mass $H$ and $N$ directed paths of positive integer masses
$w_1,\ldots,w_N$, with $H+\sum_jw_j=n$. Conditional on $\mathcal F$,
the paths are completed by a uniform permutation $\tau_N$ and
$K_n=C+K(\tau_N)$. Put $S_2=\sum_jw_j^2$ and
\[
 u_m(t)=\frac{(t)_m}{m!},\qquad u_0(t)=1.
\]
Then
\begin{equation}
 G_n(t)=\Ee[t^C u_N(t)],\qquad
 \frac{d\Pp_{n,q}|_{\mathcal F}}{d\Pp_n|_{\mathcal F}}
   =\frac{q^C u_N(q)}{G_n(q)}.
 \label{eq:tilted-reveal}
\end{equation}
Under $\Pp_{n,q}$ the conditional completion is exactly Ewens$(q)$
on the $N$ paths. Independently sample $r$ distinct physical labels,
$1\le r\le n$, and let $\Pi_{n,r}$ be their cycle partition.
Let $B_{n,r}$ be the event that a sample hits a closed cycle or two
sampled labels lie on the same open path. For $n\ge2$,
\begin{equation}
 \varepsilon_{n,r}:=\Pp_n(B_{n,r})
 \le \frac{r\Ee H}{n}
       +\frac{r(r-1)\Ee S_2}{2n(n-1)}.
 \label{eq:sample-bad}
\end{equation}
For every $q>0$,
\begin{equation}
 d_{\rm TV}\bigl(\mathcal L_{n,q}(\Pi_{n,r}),\mathcal E_{q,r}\bigr)
 \le \Pp_{n,q}(B_{n,r})
 \le \min\left\{1,
       \frac{\sqrt{G_n(q^2)}}{G_n(q)}\sqrt{\varepsilon_{n,r}}\right\}.
 \label{eq:tilted-sample-cs}
\end{equation}
\end{lemma}

\begin{proof}
The cycle count of a uniform permutation has generating polynomial
$u_m(t)$: insert each successive label either as a new singleton or
after an earlier label. Conditional expectation proves
\eqref{eq:tilted-reveal}, including the empty completion $N=0$.
Tilting the conditional uniform law weights a permutation by
$q^{K(\tau_N)}$, giving probability $q^{K(\tau_N)}/(q)_N$.
Its restriction to any specified distinct path labels is Ewens$(q)$.
For example, in the insertion construction label $j$ starts a new
cycle with probability $q/(q+j-1)$ and is inserted after each earlier
label with probability $1/(q+j-1)$; deleting labels and exchangeability
give sampling consistency.

Conditional on $\mathcal F$ and the physical sample, $B_{n,r}$ is
known. On its complement the sampled vertices occupy distinct paths,
so their conditional cycle partition is $\mathcal E_{q,r}$, whatever
the selected paths and their weights. Averaging gives the first
inequality in \eqref{eq:tilted-sample-cs}. A union bound charges a
closed-cycle hit by $rH/n$ and a same-path pair by
$\binom r2\sum_jw_j(w_j-1)/(n(n-1))$, proving
\eqref{eq:sample-bad}. Finally Cauchy--Schwarz on the full augmented
space gives
\[
 \Pp_{n,q}(B_{n,r})
 \le \left(\Ee\left[\left(\frac{q^{K_n}}{G_n(q)}\right)^2\right]\right)^{1/2}
          \Pp_n(B_{n,r})^{1/2}
 =\frac{\sqrt{G_n(q^2)}}{G_n(q)}\sqrt{\varepsilon_{n,r}}.
\]
\end{proof}

\begin{proposition}[Fixed-overlap transfer for $0<q\le1$]
\label{prop:tilt-transfer}
In Lemma~\ref{lem:tilted-sampling}, suppose that for a fixed
$p\in(0,1]$,
\begin{equation}
 \Ee H\le 2/p,\qquad
 \Ee S_2\le (1+4/p^2)n,\qquad
 \Pp_n(N<np/4)\le e^{-np/16}.
 \label{eq:tilt-input}
\end{equation}
Uniformly over all such laws, for every fixed $0<t\le1$,
\begin{equation}
 t^{2/p}u_n(t)\le G_n(t)\asymp_{p,t} n^{t-1}.
 \label{eq:tilt-normalizer}
\end{equation}
For fixed $0<q\le1$ and $1\le r\le n$,
\begin{equation}
 d_{\rm TV}\bigl(\mathcal L_{n,q}(\Pi_{n,r}),\mathcal E_{q,r}\bigr)
 \le \min\{1,C_{p,q}r^2/n\}.
 \label{eq:tilted-sample-sharp}
\end{equation}
The same order holds for sampling with replacement. In particular the
sampling laws converge for $r=o(\sqrt n)$. Under $\Pp_{n,q}$ the
ranked normalized cycle lengths converge in distribution in $\ell^1$
to $\PD(0,q)$, their physical size-biased order converges in $\ell^1$
to $\GEM(0,q)$, and the cycle fraction of a uniform label converges
to $\mathrm{Beta}(1,q)$.
\end{proposition}

\begin{proof}
For $0<t\le1$, $u_m(t)$ decreases in $m$ and
$u_m(t)\asymp_t(m+1)^{t-1}$, by the gamma-ratio formula. Since
$C\le H$, Jensen's inequality gives
\[
 G_n(t)\ge u_n(t)\Ee t^C
 \ge u_n(t)t^{\Ee C}\ge u_n(t)t^{2/p}.
\]
This requires no independence of $C$ and $N$. On
$A_n=\{N\ge np/4\}$, $t^C\le1$ and
$u_N(t)\le C_{p,t}n^{t-1}$. On $A_n^{\rm c}$, $t^Cu_N(t)\le1$,
so the last bound in \eqref{eq:tilt-input} proves the upper estimate
in \eqref{eq:tilt-normalizer}.

Integrate the tilt over the still-unrevealed completion. The density
in \eqref{eq:tilted-reveal} is bounded by $C_{p,q}$ on $A_n$, and
its total mass on the complement is at most
$C_{p,q}n^{1-q}e^{-np/16}$. The same assertions hold after adding the
independent sample to the reveal. Since $B_{n,r}$ is measurable in
this enlarged reveal, \eqref{eq:sample-bad} yields
\[
 \Pp_{n,q}(B_{n,r})
 \le C_{p,q}\left(\frac{r^2}{n}+n^{1-q}e^{-np/16}\right)
 \le C'_{p,q}\frac{r^2}{n}.
\]
The constants absorb the exponential term and the case $n=1$.
This proves \eqref{eq:tilted-sample-sharp}. Replacing distinct labels
by iid uniform labels costs at most $r(r-1)/(2n)$ in total variation.
All constants are for fixed $p,q$; uniformity as $q\downarrow0$ is
not asserted.

For clarity, the full-density argument also proves the originally
available, weaker estimate
\begin{equation}
 \Ee\left[\left(\frac{q^{K_n}}{G_n(q)}\right)^2\right]
 =\frac{G_n(q^2)}{G_n(q)^2}\le C_{p,q}n^{(q-1)^2},\qquad
 d_{\rm TV}\le\min\{1,C_{p,q}r n^{-q(2-q)/2}\}.
 \label{eq:tilted-l2-rate}
\end{equation}
The stronger bound uses the measurability of the particular bad event.

Every fixed iid sample partition now converges to the Ewens$(q)$
law. The exchangeable paintbox correspondence identifies the ranked
limit as $\PD(0,q)$ \cite[Chapter~3]{Pitman2006}. To check the topology,
let $M_{n,r}$ be the physical mass missed by $r$ iid uniform labels.
A further independent label hits a previously unseen cycle with
conditional probability $M_{n,r}$. Thus for $r<n$,
\begin{equation}
 \left|\Ee_{n,q}M_{n,r}-\frac{q}{q+r}\right|
 \le C_{p,q}\frac{(r+1)^2}{n}.
 \label{eq:tilted-unseen-mass}
\end{equation}
The mass beyond the largest $r$ cycles is at most $M_{n,r}$, since
at most $r$ cycles have been sampled. Hence the expected ranked
tails vanish by first taking $n\to\infty$ and then $r\to\infty$;
this supplies $\ell^1$ tightness and rules out loss of mass. For
physical size bias, order cycles by their first occurrence in an
infinite iid label sample. After its first $r$ distinct cycles the
remaining mass is no greater than the mass missed after $r$ draws.
The same tail argument and finite size-biased sampling give the
$\GEM(0,q)$ limit and its first-coordinate beta law. The quantity
$q/(q+r)$ is the expected unseen mass after $r$ draws, not the exact
GEM tail after $r$ distinct cycles; the latter is
$(q/(q+1))^r$ in the limit.
\end{proof}

\begin{corollary}[Cycle-tilted comparable-rate Luce permutations]
\label{cor:tilted-pd}
Suppose $\max_i\theta_{n,i}/\min_i\theta_{n,i}\le\kappa<\infty$.
For every fixed $0<q\le1$, all conclusions of
Proposition~\ref{prop:tilt-transfer} hold with $p=1/\kappa$.
They are uniform over deterministic rate assignments and require no
limiting empirical rate distribution.
\end{corollary}

\begin{proof}
Take all labels in the band of Lemma~\ref{lem:colour-moments}.
Then its masses are physical, $C\le H$, and
$\Ee M\ge n/\kappa$, $\Ee M\le n$. The stated moment and Chernoff
bounds give \eqref{eq:tilt-input}, and its conditional uniform
completion gives the structural hypotheses.
\end{proof}

\paragraph{Scope and provenance.}
This fixed-parameter, fixed-overlap corollary closes the positive-tilt
good-event gap recorded in the clock-augmentation research notes.
It does not extend the un-tilted spectral criterion automatically to
positive tilts with exceptional rates, to a growing parameter $q_n$,
or to complex weights. The proof uses only the conditional completion
and moment interfaces already established here. Reading Pagano's
Cohen--Lenstra second-moment argument prompted the focus on whether a
small exceptional set can carry substantial tilted weight; no
class-group theorem is a premise of this proof. The provenance and
precise source links are recorded in the accompanying proof audit.

\paragraph{Acknowledgment of AI assistance.}
GPT and Claude were used in the development of the manuscript. Gemini proposed
using the bounded occupation of an injective orbit to remove the channel-gap
hypothesis. Claude reviewed that argument and supplied the separated-block
example. Codex assisted with the marginal stability inequality, the
regeneration estimates, and manuscript revision. Claude proposed the
two-colour marking proof. Codex developed the finite-size bounds and
weighted-prefix coupling and assisted with proof checks and exposition.

\end{document}